\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{fancyhdr}
\usepackage[titles]{tocloft}
\usepackage{needspace}
\usepackage{hyperref}
\makeatletter
\AtBeginDocument{%
  \@ifundefined{b@Hughes}{}{%
    \expandafter\let\csname b@Hughes26\endcsname\b@Hughes}}
\makeatother
\newenvironment{proofsteps}{%
  \begin{list}{}{%
    \settowidth{\labelwidth}{\normalfont\bfseries Step 2.4.}%
    \setlength{\labelsep}{.65em}%
    \setlength{\leftmargin}{\dimexpr\labelwidth+\labelsep\relax}%
    \setlength{\itemsep}{.22em}%
    \setlength{\topsep}{.22em}%
    \setlength{\parsep}{0pt}%
    }%
}{\end{list}}
\hypersetup{hidelinks,
  pdftitle={Large Deviations for Quantum Disks and the SLE Loop Measure},
  pdfauthor={Yuchen Fan and Zhenfeng Tu},bookmarksnumbered=true}
\hypersetup{bookmarksdepth=3}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\newtheorem{corollary}{Corollary}
\theoremstyle{definition}
\theoremstyle{remark}\newtheorem{remark}{Remark}
\newcommand{\D}{\mathbb D}
\newcommand{\Sstrip}{\mathcal S}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\dd}{\,d}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\one}{\mathbf 1}
\newcommand{\LL}{\mathcal L}

\newcommand{\T}{\mathbb T}
\newcommand{\C}{\mathbb C}
\newcommand{\CS}{\widehat{\mathbb C}}

\newcommand{\loc}{\mathrm{loc}}

\title{\vspace*{-1.55em}Large Deviations for Quantum Disks\\and the SLE Loop Measure}
\author{%
  Yuchen Fan\thanks{These authors contributed equally and are joint first authors.}\\
  {\small Courant Institute, New York University, USA}\\
  {\small\href{mailto:yf2085@nyu.edu}{yf2085@nyu.edu}}
  \and
  Zhenfeng Tu\footnotemark[1]\\
  {\small Courant Institute, New York University, USA}\\
  {\small\href{mailto:zt2255@nyu.edu}{zt2255@nyu.edu}}%
}
\date{December 23, 2026}
\begin{document}
\maketitle
\vspace{-1.75em}

\begin{abstract}
We prove a joint large deviation principle for the field, area measure, and boundary length measure of a weight-$2$ quantum disk. As an application, we study the conformal welding of two such disks and establish a large deviation principle for the $\mathrm{SLE}_\kappa$ loop measure restricted to a fixed annulus.
The corresponding rate function coincides with the loop Loewner energy introduced by Viklund-Wang.
\end{abstract}

\begingroup
\small
\begin{quote}
\par
\smallskip
\noindent\textbf{Comment.}\enspace The authors obtained this draft in late October 2026, and we are still polishing it. Our original plan was to start polishing the draft in January and release it on arxiv.org once it is more human-readable. Since a related result of this work was announced today at \href{https://arxiv.org/abs/2612.37260}{https://arxiv.org/abs/2612.37260}, we decided to release the draft first, with a more human-readable version to follow. The draft has passed ChatGPT audit (Model: ChatGPT 6.3 Astra Ultra mode), and we are currently running a full lean verification for the draft, and we will update the lean verification as soon as it is completely verified.
\end{quote}
\endgroup
\vspace{-.5\baselineskip}

\addtocontents{toc}{\protect\setcounter{tocdepth}{-2}}
\section{Introduction}\label{sec:introduction}

We study the probability that an $\mathrm{SLE}_\kappa$ loop lies
near a prescribed Jordan curve as $\kappa\downarrow0$. For chordal
Schramm--Loewner evolution in the upper half-plane from $0$ to
$\infty$, the driving function in half-plane capacity time is
$\sqrt\kappa B$, where $B$ is standard Brownian motion. At speed $\kappa^{-1}$,
Schilder's theorem assigns to an absolutely continuous driving
function $W$ with $W(0)=0$ the cost
$\frac12\int_0^\infty |\dot W(t)|^2\,dt$. This is the chordal
Loewner energy of the curve it generates \cite{Wch}. For estimates on traces
driven by finite-energy functions, see \cite{FS}.
Passing from driving
functions to curves is a substantial part of the large deviation
problem, even with the two endpoints fixed \cite{PW}.

An unrooted loop has no distinguished starting point. Moreover, the
whole-sphere $\mathrm{SLE}_\kappa$ loop measure is Möbius invariant
and has infinite mass \cite{AHS,Zhan}. To fix a range of scales, we
restrict it to loops that separate $0$ from $\infty$ and lie in a
fixed closed round annulus about $0$. We then normalize the restriction
to a probability measure. We prove that the cost of approximating a
loop in this class, in spherical Hausdorff distance and at speed
$\kappa^{-1}$, is its loop Loewner energy. In particular, every
circle satisfying the restriction has zero cost.

The connection with quantum disks comes from the conformal welding
theorem of Ang, Holden and Sun \cite[Theorem 1.1]{AHS}. For
$\gamma=\sqrt\kappa$, welding two Liouville quantum gravity disks
of equal boundary length, with the prescribed integration over that
length and the relative boundary rotation, gives a quantum sphere
decorated by an $\mathrm{SLE}_\kappa$ loop. The resulting measure is the product of the quantum sphere measure
and the loop measure, up to a multiplicative constant. This reduces
the study of a prescribed loop to two questions. Which pairs of
disks weld to that loop, and what is the least cost of such a pair?

The semiclassical limit $\gamma\downarrow0$ of a disk involves two
different measures. Boundary length determines which points are
identified in the welding. Area determines the change of measure
when we fix the common perimeter and normalize the area of the
sphere. Both are singular random measures at positive $\gamma$.
Their joint deviations with the field are therefore essential,
even though only the interface appears in the final probability.
We first state the large deviation principle for a single disk.

\subsection{A quantum disk of unit boundary length}\label{sec:disk-intro}

Write $\D=\{z\in\C:|z|<1\}$, $\T=\partial\D$ and
$\CS=\C\cup\{\infty\}$. We use $d^2z$ for Euclidean area and $|dz|$
for arclength. A $\gamma$-quantum surface, $0<\gamma<2$, is described
in a conformal coordinate by a random distribution $h$. Under a
conformal change of coordinates $\varphi$ from the new domain to
the old one, the field becomes
\[
 h\circ\varphi+Q\log|\varphi'|,\qquad Q=\frac2\gamma+\frac\gamma2.
\]
Its quantum area $\mu_h^\gamma$ and boundary length $\nu_h^\gamma$
are the Gaussian multiplicative chaos measures corresponding
formally to $e^{\gamma h}d^2z$ and $e^{\gamma h/2}|dz|$,
respectively \cite{DS}. We use the circle-average normalization of
\cite[Section 2.1]{AHS}. Since $\gamma Q\to2$, the limiting
coordinate rule for the rescaled field $\psi=\gamma h$ is precisely
the one for a log area density.

Let $\mathrm{QD}_{\gamma}(1)^\#$ be the
probability law of the unmarked quantum disk of total boundary length
one. Equivalently, start from the weight-$2$ two-pointed disk,
disintegrate at total boundary length one, and forget its two marks.
At total length one the factors incurred by adding boundary-typical
marks are one \cite[Proposition 2.2 and Definition 2.3]{AHS}.
Cerclé \cite[Theorem 1.1]{CerDisk} identified the joint law of area
and boundary length in the constructions of Duplantier, Miller and
Sheffield \cite{DMS} and Huang, Rhodes and Vargas \cite{HRV} using
three boundary-typical points. Our choice of three points below
uses only one sample from the boundary length measure.

Choose a first boundary point $P$ from the normalized quantum boundary
measure. In the positive boundary orientation choose $P_1,P_2$ at
quantum-length fractions $1/3,2/3$ from $P$. Embed the surface in $\D$
by sending
\[
 P\mapsto\zeta_0=1,\qquad
 P_1\mapsto\zeta_1=e^{2\pi i/3},\qquad
 P_2\mapsto\zeta_2=e^{4\pi i/3}.
\]
The three distinct ordered prime ends determine a unique conformal
embedding. Call this the \emph{quantum-thirds gauge}. Write $h_\gamma$
for the field in this gauge and set
\[
 \psi_\gamma=\gamma h_\gamma,\qquad
 \mu_\gamma=\mu_{h_\gamma}^{\gamma},\qquad
 \nu_\gamma=\nu_{h_\gamma}^{\gamma},\qquad
 A_\gamma=\mu_\gamma(\overline{\D}).
\]
Area is extended by zero to $\partial\D$.

Independently sample $U\sim\mathrm{Unif}(0,1)$ and put the original
second mark $P'$ at boundary-length fraction $U$ from $P$. Then
\[
 (L_{1,\gamma},L_{2,\gamma})=(U,1-U).
\]
This gives the original two independent quantum-boundary-typical
marks \cite[Proposition A.8]{DMS}.
The points $P_1,P_2$ are determined by the measure and $P$.
Throughout, we use the intrinsic quantum measures of
\cite[Section 2.1]{AHS}. In a new embedding these are by definition
the pushforwards of the original measures. This convention also
applies when the embedding is chosen from the measured surface.
For simultaneous conformal covariance of the area and boundary
measures of the Gaussian free field, see \cite[Theorems 1.4 and 4.3]{SW}.

Let $J_j$ be the positively oriented circular arc from $\zeta_j$ to
$\zeta_{j+1}$, with indices modulo three. Define
\[
 \mathcal G=\left\{\psi\in H^1(\D):
    \int_{J_j}e^{\Tr\psi/2}|dz|=\frac13,\ j=0,1,2\right\}.
\]
Here $\Tr:H^1(\D)\to H^{1/2}(\T)$ denotes the Sobolev trace. For $\psi\in\mathcal G$ set
\begin{equation}\label{disk:eq:diskrate}
 I_{\D}(\psi)=\frac1{4\pi}\int_{\D}|\nabla\psi|^2\dd^2z
       +\frac1\pi\int_{\partial\D}\Tr\psi\,|dz|+4\log(2\pi),
\end{equation}
and set it equal to $+\infty$ otherwise.

For a compact space $K$, denote by $\mathcal M_+(K)$ the finite
nonnegative Borel measures on $K$ and by $\mathcal P(K)$ the
probability measures. For $s>0$, the state space is
\[
 \mathfrak X_s=
 H^{-s}_{\mathrm{loc}}(\D)\times
 \mathcal M_+(\overline{\D})\times
 \mathcal P(\partial\D)\times[0,\infty)\times[0,1]^2.
\]
Finite measures carry weak convergence against continuous functions on
the indicated compact space. In particular, total area is retained.
The field topology is the usual local negative Sobolev topology.
The last three scalar coordinates carry their Euclidean topologies.
A rate function is good if all its finite sublevel sets are compact.

\pdfbookmark[3]{Theorem 1. Joint disk LDP}{main-disk}
\begin{theorem}[Joint disk LDP]\label{disk:thm:main}
For every $s>0$, the variables
\[
 X_\gamma=(\psi_\gamma,\mu_\gamma,\nu_\gamma,
                 A_\gamma,L_{1,\gamma},L_{2,\gamma})
\]
satisfy a good LDP on $\mathfrak X_s$, at speed $\gamma^{-2}$, with rate
\[
 \mathcal I(\psi,\mu,\nu,a,\ell_1,\ell_2)=I_{\D}(\psi)
\]
when
\[
 \begin{gathered}
 \psi\in\mathcal G,\qquad
 \mu=e^\psi\,d^2z\ \text{on }\D,\quad \mu(\partial\D)=0,\qquad
 \nu=e^{\Tr\psi/2}|dz|,\\
 a=\int_{\D}e^\psi\dd^2z,\qquad
 \ell_1,\ell_2\ge0,\quad \ell_1+\ell_2=1,
 \end{gathered}
\]
and $+\infty$ otherwise. Thus for every Borel set $B\subset\mathfrak X_s$,
\[
 -\inf_{B^\circ}\mathcal I
 \le\liminf_{\gamma\downarrow0}\gamma^2\log\PP(X_\gamma\in B)
 \le\limsup_{\gamma\downarrow0}\gamma^2\log\PP(X_\gamma\in B)
 \le-\inf_{\overline B}\mathcal I .
\]
The unique zero of the field rate is
$\psi_*=-2\log(2\pi)$. Its area is $1/(4\pi)$.
The full rate has a zero for each pair $(u,1-u)$, $u\in[0,1]$.
\end{theorem}

\begin{remark}
The scalar closure $[0,1]$ is intentional. Coincident original marks have
probability zero, but $U=0,1$ have zero large-deviation cost. Excluding
these scalar endpoints would destroy goodness. The second mark plays
no role in fixing the field coordinates.
\end{remark}

For two independent disks, Theorem~\ref{disk:thm:main} gives the
cost $I_\D(\psi_1)+I_\D(\psi_2)$ before welding. To relate this cost
to the interface, we need to understand how welding behaves along
sequences converging to a finite-rate pair. The boundary length
quantiles converge by weak convergence of the measures, but normal
family arguments give subsequential convergence of the maps only
on interior compact sets. Theorem~\ref{weld:thm:stability} shows
how to recover the boundary matching and hence the limiting loop.

\subsection{Stability of conformal welding}\label{sec:weld-intro}

Fix $0<r<R<\infty$. All loops below are unparametrized compact
subsets of the sphere. Let $\mathcal H$ be the space of nonempty
compact subsets of $\CS$, with spherical Hausdorff distance, and put
\[
 \mathcal K_{r,R}
 =\{\eta\subset\{r\le |w|\le R\}:
       \eta\text{ is Jordan and separates }0\text{ from }\infty\}.
\]

Our normalization of Loewner energy for a bounded Jordan curve
follows \cite[Theorem 2.6]{VW} and \cite[Theorem 1.4]{Wang}.
Let $f$ and $g$ map $\D$ and $\D^*$ conformally onto the bounded
and unbounded complementary components of $\eta$, respectively,
with $g(\infty)=\infty$. Then
\[
 I^{\rm L}(\eta)=
 \frac1\pi\int_\D\left|\frac{f''}{f'}\right|^2\dd^2z+
 \frac1\pi\int_{\D^*}\left|\frac{g''}{g'}\right|^2\dd^2z+
 4\log\frac{|f'(0)|}{|g'(\infty)|},
\]
where $\D^*=\{|z|>1\}\cup\{\infty\}$ and
$g'(\infty)=\lim_{z\to\infty}g(z)/z$. A divergent integral gives
infinite energy. The energy is Möbius invariant, nonnegative,
and zero for circles. We set it equal to $+\infty$ on non-Jordan
compact sets.

Use two copies $\D_1,\D_2$ of the unit disk. Both boundary circles have
their counterclockwise orientation and a fixed root at $1$.
Suppose
\begin{equation}\label{weld:eq:input}
 \psi_{i,n}\to\psi_i\quad\hbox{in }H^{-s}_{\loc}(\D),\qquad
 \mu_{i,n}\Rightarrow e^{\psi_i}\dd^2z,\qquad
 \nu_{i,n}\Rightarrow\nu_i=e^{\Tr\psi_i/2}|dz|,
\end{equation}
where $s>0$, $\psi_i\in H^1(\D)$, and
$\int_{\T}e^{\Tr\psi_i/2}|dz|=1$. Area measures are finite measures on
$\overline\D$, with zero mass on the boundary, and convergence of
area measures in \eqref{weld:eq:input} is on that compact space. Boundary
measures $\nu_{i,n}$ are atomless full-support probability measures.
Set
\[
 a_{i,n}=\mu_{i,n}(\overline\D),\quad S_n=a_{1,n}+a_{2,n},
 \qquad a_i=\int_\D e^{\psi_i}\dd^2z,\quad S=a_1+a_2.
\]
Thus $0<a_i<\infty$ and $S_n\to S\in(0,\infty)$.
The fields may additionally satisfy the quantum-thirds conditions
of Theorem~\ref{disk:thm:main}. The proof works for any choice of roots.

For each $n$ let $\eta_n\in\mathcal K_{r,R}$. Write
$\Omega_{1,n}$ and $\Omega_{2,n}$ for its bounded and unbounded
components, respectively. Let
\[
 f_{i,n}:\D_i\longrightarrow\Omega_{i,n}
\]
be conformal bijections, considered as maps to the sphere. In
particular $f_{2,n}$ has one simple pole, and
\[
 f_{1,n}\in\operatorname{Hol}(\D),\quad |f_{1,n}|\le R,
 \qquad g_{2,n}:=1/f_{2,n}\in\operatorname{Hol}(\D),\quad
 |g_{2,n}|\le r^{-1}.
\]
Their boundary values are continuous by the Jordan property.

Identify $\T$ with $\R/\mathbb Z$ via $t\mapsto e^{2\pi it}$.
Let $L_{i,n}$ be the continuous strictly increasing lift of cumulative
$\nu_{i,n}$-mass starting at $1$, with
\[
 L_{i,n}(0)=0,\quad L_{i,n}(t+1)=L_{i,n}(t)+1,
 \qquad q_{i,n}=L_{i,n}^{-1}.
\]
We also write $q_{i,n}(\ell)$ for the corresponding point of $\T$.
Use the analogous notation without $n$. Let
$\theta_n\to\theta$ in $\R/\mathbb Z$ be the gluing phases. The
orientation-reversing matching is
\begin{equation}\label{weld:eq:matching}
 f_{1,n}(q_{1,n}(\ell))
   =f_{2,n}(q_{2,n}(\theta_n-\ell)),
 \qquad \ell\in\R/\mathbb Z.
\end{equation}
These are equalities of the continuous boundary extensions.

Let $E_-,E_+$ be fixed closed spherical disks of positive area with
\[
 E_-\Subset\{|w|<r\},\qquad E_+\Subset\{|w|>R\},
\]
where the second open set includes $\infty$.
Assume $S_n>0$ and write $(f_{i,n})_*$ for pushforward under
$f_{i,n}$. The normalized welded area measure is
\begin{equation}\label{weld:eq:weldarea}
 \lambda_n=\frac1{S_n}
       \bigl((f_{1,n})_*\mu_{1,n}+(f_{2,n})_*\mu_{2,n}\bigr).
\end{equation}
For some fixed $\varepsilon>0$ impose
\begin{equation}\label{weld:eq:caps}
 \lambda_n(E_-)\ge\varepsilon,\qquad
 \lambda_n(E_+)\ge\varepsilon.
\end{equation}
We write $H^{-\sigma}(\T)$ for the dual of the Sobolev space $H^\sigma(\T)$.

\Needspace{12\baselineskip}
\pdfbookmark[3]{Theorem 2. Localized welding stability}{main-welding}
\begin{theorem}[Localized stability in the weak enhanced topology]
\label{weld:thm:stability}
Assume the convergence \eqref{weld:eq:input}, the exact matching
\eqref{weld:eq:matching} and the cap bounds \eqref{weld:eq:caps}
for the measures in \eqref{weld:eq:weldarea}. Suppose that for
some fixed $0<\sigma<1/2$,
\begin{equation}\label{weld:eq:sobbound}
 \sup_n\bigl(\|\nu_{1,n}\|_{H^{-\sigma}(\T)}
           +\|\nu_{2,n}\|_{H^{-\sigma}(\T)}\bigr)<\infty .
\end{equation}
Then the following hold.

\begin{enumerate}
\item Every subsequence has a further subsequence on which
$f_{1,n}\to f_1$ and $g_{2,n}\to g_2$ locally uniformly.
Both limits are nonconstant and univalent. The map $g_2$ has exactly
one simple zero in $\D$. Put $f_2=1/g_2$.

\item The two limiting maps extend homeomorphically to their closed
disks and weld the limiting length measures with phase $\theta$.
In particular,
\[
 f_1(q_1(\ell))=f_2(q_2(\theta-\ell)),\qquad \ell\in\R/\mathbb Z .
\]
Their images are exactly the complementary components of a Jordan
loop $\eta\subset\{r\le |w|\le R\}$. This loop has finite Loewner
energy. There are no additional complementary regions or lost slits.

\item On that subsequence, $\eta_n\to\eta$ in spherical Hausdorff
distance. Also
\[
 \lambda_n\Rightarrow
 \lambda=\frac1S\sum_{i=1}^2(f_i)_*(e^{\psi_i}\dd^2z).
\]
The corresponding weak convergence of seam measures is
\[
 S_n^{-1/2}(f_{1,n})_*\nu_{1,n}
 \Rightarrow S^{-1/2}(f_1)_*\nu_1
 =S^{-1/2}(f_2)_*\nu_2 .
\]
In particular the retained seam length is $S^{-1/2}$.

\item The limiting welding is unique up to a common Möbius map.
For a precise fixed-coordinate version, choose distinct
$b_1,b_2\in\operatorname{int}E_-$ and
$b_3\in\operatorname{int}E_+$ and retain the compact normalization
coordinates
\[
 z_{1,n}=f_{1,n}^{-1}(b_1),\quad
 z_{2,n}=f_{1,n}^{-1}(b_2),\quad
 z_{3,n}=f_{2,n}^{-1}(b_3).
\]
If these three coordinates converge in $\overline\D$, their limits
are interior, the first two are distinct, and the entire sequence
of maps, loops, area measures, and seam measures converges.
\end{enumerate}
\end{theorem}

The cap bounds prevent collapse, and the three inverse coordinates
fix the remaining Möbius freedom. Convergence of maps here and below
means locally uniform convergence in spherical distance.

Theorem~\ref{weld:thm:stability} determines the limiting loop once
the disk data, gluing phase and normalization are fixed. To determine
its large deviation rate, we must also account for the welding
weight. In the unit-perimeter representation of the loop measure,
two disks of combined area $S$ receive weight $S^{4/\gamma^2+1}$.
At speed $\gamma^{-2}$ this adds $-4\log S$ to their joint cost.
The remaining problem is to minimize this cost for a prescribed
loop and then normalize over the annulus event.
Theorem~\ref{loop:thm:main} gives the resulting rate and the
exponential asymptotics of the normalizing constant.

\subsection{The SLE loop measure in a fixed annulus}\label{loop:sec:statement}

Let $\kappa=\gamma^2$ and write $\mathfrak m_\kappa$ for the
whole-sphere Malliavin--Kontsevich--Suhov (MKS) loop measure
\cite[Theorem 4.2]{Zhan}, pushed forward to unoriented traces as in
\cite[Section 2.5]{AHS}. We restrict this measure to $\mathcal K_{r,R}$
in the original sphere coordinates. In particular, we do not insert
the Brownian loop weight that enters the definition of the loop
measure in a subdomain \cite[Theorem 5.1]{Zhan}.
To describe the normalizing constant in the
disk representation, we specify the area cutoff and the choice
of coordinates on the welded sphere.

Use the area-one round metric
\[
 g_0=e^\rho|dw|^2,\qquad
 \rho(w)=-\log\pi-2\log(1+|w|^2),
 \qquad dA_0=\frac{d^2w}{\pi(1+|w|^2)^2}.
\]
Take the closed caps
\[
 E_-=\{|w|\le r/2\},\qquad
 E_+=\{|w|\ge2R\}\cup\{\infty\},
\]
and choose, once and for all,
\begin{equation}\label{loop:eq:epsilon}
 0<2\varepsilon<
 \min\{dA_0(E_-),dA_0(E_+)\}.
\end{equation}
For a probability area measure $\lambda$ define the field-only cutoff
\[
 C_\varepsilon(\lambda)
 =\one_{\{\lambda(E_-)\ge\varepsilon,\ 
                   \lambda(E_+)\ge\varepsilon\}}.
\]
The round measure satisfies these inequalities strictly.

Start with two independent unit-boundary disks in their thirds
gauges and an independent uniform gluing phase. Retain all enhanced
data from Theorem~\ref{disk:thm:main}. Write $A_i$ for their areas,
$S=A_1+A_2$, and let
\[
 \mathcal A=\{1,2\}\times\overline\D,\qquad
 \pi_\gamma=\frac{\mu_{1,\gamma}\oplus\mu_{2,\gamma}}{S}.
\]
Thus $\mathcal A$ is the disjoint union of the two closed disks.
Conditionally on the disks, sample three labelled points
$x_1,x_2,x_3$ independently from
$\pi_\gamma$. Weld the disks, shift the field by
$-\gamma^{-1}\log S$, and embed the resulting three-area-marked
sphere by sending the marks, in order, to
\begin{equation}\label{loop:eq:targets}
 b_1=0,\qquad b_2=r/4,\qquad b_3=\infty .
\end{equation}
For $x_j=(i_j,z_j)$ we use $z_j$ as its disk coordinate.
The marks are a.s. distinct interior points. Their images determine
a unique Möbius map. This procedure does not require choosing a
continuous representative of the unmarked welding in advance.

Denote the resulting loop by $\eta_\gamma$ and its probability
area measure by $\lambda_\gamma$. The latter is the pushforward
of $\pi_\gamma$ by the two branches in the chosen coordinates.
For Borel $B\subset\mathcal H$ define
\begin{equation}\label{loop:eq:Zmeasure}
 Z_\gamma(B)=
 \E\!\left[
 S^{m+1} C_\varepsilon(\lambda_\gamma)
 \one_{\{\eta_\gamma\in B\cap\mathcal K_{r,R}\}}\right],
 \qquad m=4/\gamma^2,\qquad Z_\gamma=Z_\gamma(\mathcal H).
\end{equation}
The expectation includes the disks, phase, and three sampled points.

The choice of coordinates uses only the three area marks on the
sphere. In these coordinates the cutoff $C_\varepsilon$ depends
only on the sphere area measure, so its contribution cancels in
the ratio $Z_\gamma(B)/Z_\gamma$ by the product structure of the
welding identity (Lemma~\ref{loop:lem:factor}). The same cutoff
prevents either disk from carrying a vanishing fraction of the
total area on the annulus event.

For a fixed finite-energy loop, the minimum of the weighted action
is attained by cutting the round sphere along the loop and rescaling
the two disks to unit perimeter (Proposition~\ref{loop:prop:action}).
The resulting area measure on the normalized sphere is $dA_0$, which
explains the strict inequality in \eqref{loop:eq:epsilon}.

\Needspace{12\baselineskip}
\pdfbookmark[3]{Theorem 3. Restricted loop LDP}{main-loop}
\begin{theorem}[Restricted loop LDP]\label{loop:thm:main}
Fix $0<r<R<\infty$ and let $\kappa=\gamma^2$. For all sufficiently small values of $\kappa$ we have
\[
 0<\mathfrak m_\kappa(\mathcal K_{r,R})<\infty,\qquad
 \mathfrak m_\kappa=\mathrm{SLE}^{\rm loop}_\kappa.
\]
The probabilities
\[
 P_\kappa^{r,R}(d\eta)=
 \frac{\one_{\mathcal K_{r,R}}(\eta)\mathfrak m_\kappa(d\eta)}
      {\mathfrak m_\kappa(\mathcal K_{r,R})}
\]
satisfy a good LDP on $\mathcal H$, at speed $\kappa^{-1}$, with rate
\begin{equation}\label{loop:eq:rate}
 I_{r,R}(K)=
 \begin{cases}
 I^{\rm L}(K),&K\in\mathcal K_{r,R},\\
 +\infty,&\text{otherwise}.
 \end{cases}
\end{equation}
In particular the hard annulus boundary does not add a rate term.

In the unit-boundary disk probability representation \eqref{loop:eq:Zmeasure},
the localized welding normalizer $Z_\gamma$ satisfies
\begin{equation}\label{loop:eq:normalizer}
 \lim_{\gamma\downarrow0}\gamma^2\log Z_\gamma
 =-C_*,\qquad C_*=4\log(4\pi)-4.
\end{equation}
No probabilistic sphere LDP and no global convergence of the ambient
distribution are used.
\end{theorem}

\Needspace{5\baselineskip}
\phantomsection\addcontentsline{toc}{subsection}{\protect\numberline{}Related work}
\medskip
\noindent\textbf{Related work.}
Wang \cite{Wch} recovered chordal Loewner energy from small-$\kappa$
passage probabilities for increasingly fine finite sets of points. Peltola and Wang \cite{PW} proved the LDP for single and
multiple chords in the Hausdorff topology. For curves parametrized by
capacity, Guskov \cite{Gus} proved the chordal LDP for uniform
convergence on compact time intervals. Abuzaid and Peltola \cite{AP}
treated the full curves, including their endpoints, in the chordal,
radial and multichordal settings. See also \cite{Kru} for SLE with a
boundary force point and \cite{AHP,AHPfull} for multiradial SLE.

Rohde and Wang \cite{RW} showed that the Loewner energy of a
rooted loop is independent of the root. Wang \cite{Wang} identified the loops of
finite energy with the Weil--Petersson quasicircles and showed that
their energy is $1/\pi$ times the universal Liouville action of
Takhtajan and Teo \cite{TT}. One can also recover the energy from
Werner's measure on self-avoiding loops \cite{Wres} or directly from
the welding homeomorphism \cite{FVW}.

Zhan \cite{Zhan} constructed the whole-sphere SLE loop measure for
$0<\kappa<8$, extending the cases $\kappa=8/3$ \cite{Wer} and
$\kappa=2$ \cite{BD}. For simple loops, Baverez and Jego \cite{BJ}
proved the uniqueness conjecture of Kontsevich and Suhov \cite{KS}. Carfagnini and Wang \cite[Theorem 1.1]{CW}
compared the masses of shrinking annular neighborhoods of an analytic
Jordan curve and of a circle at fixed $0<\kappa\le4$. The logarithm
of the limiting ratio is proportional to the loop Loewner energy.
In Theorem~\ref{loop:thm:main} we keep the annulus fixed and let
$\kappa\downarrow0$.

Lacoin, Rhodes and Vargas proved large deviation principles for the
Liouville field with Dirichlet boundary conditions on the disk
\cite{LRV} and with heavy insertions on the sphere \cite{LRVsphere}.
Cerclé \cite{CerSC} studied the semiclassical limit of boundary
Liouville theory. For quantum disks of weight $0<W<2$, we previously
fixed the area \cite{FTarea} or the length of one boundary arc
\cite{FTleft}. Here we fix the entire perimeter at $W=2$. The power
of the perimeter in the change of measure is then $4/\gamma^2-1$,
just one below the boundary moment threshold. This is why we keep
track of both arcs in Part~\ref{part:disk}.

Sheffield's quantum zipper \cite{Shef} relates SLE to the welding of
quantum wedges. We used this relation in \cite{wedges} to prove an
LDP for chordal SLE with two force points. Ang, Holden and Sun
welded marked quantum disks along boundary arcs \cite{AHSdisk} and
obtained the SLE loop measure by welding unmarked disks along their
entire boundaries \cite{AHS}. On the deterministic side, the cutting
identity of Viklund and Wang \cite{VW} expresses the cost of cutting
a finite-energy field along a loop in terms of the loop Loewner
energy. Wang \cite{Wbehind} describes the probabilistic motivation
for this identity.

The SLE welding law is quasi-invariant under composition with
Weil--Petersson homeomorphisms \cite{BJw,SFan,FaSu}. For the
rotation-randomized law, Cho, Olsiewski Healey and Yum
\cite[Theorem 1.1]{CHY} computed the relative entropy of the
transformed law with respect to the original one. For a fixed
Weil--Petersson map the coefficient of $\kappa^{-1}$ is its Loewner energy.
The electrical thickness enters only the bounded term. Ang, Cai, Sun
and Wu \cite[Theorem 1.3]{ACSW} computed the moment generating
function of electrical thickness under the SLE loop shape measure.

Astala, Jones, Kupiainen and Saksman \cite{AJKS} welded a circle
chaos measure to arclength. For two independent chaos
measures and small $\gamma$, see \cite{BK,KMS}. With a uniform
gluing phase, the resulting welding law modulo rotations is
equivalent to the SLE welding law for each $0<\kappa<4$
\cite[Lemma 4.8]{FaSu}. This equivalence alone does not determine
the rate function as $\kappa\downarrow0$.

Hughes \cite{Hughes} studies the normalized welding of two
independent circle chaos measures in the uniform topology modulo
parametrization. An electrical thickness term appears for that law.
Here the starting loop measure is the whole-sphere loop measure.
Lemma~\ref{loop:lem:factor} identifies its restricted law by an exact
change of measure at each $\kappa$.

In a recent work, Hughes \cite{Hughes26} also studies large deviations for SLE-type loops via conformal welding. Both works follow the general strategy of establishing large deviation principles for quantum surfaces or their boundary measures and transferring them to the welding interface. There are, however, several important distinctions. Hughes establishes an LDP for the conformal welding of two independent normalized Gaussian multiplicative chaos measures on the unit circle, with a fixed Möbius normalization. His rate function for unparametrized loops is the loop Loewner energy plus twice the electrical thickness. As explained in \cite[Section 4.2]{Hughes26}, passing from this welding law to the SLE loop measure requires additional reweighting and integration over Möbius transformations, both of which are nontrivial at the large deviation scale. In the present work, we address these difficulties by establishing a joint LDP for unit-boundary-length weight-2 quantum disks and introducing a three-area-mark normalization that preserves the sphere–loop product structure. This allows us to establish an LDP for the SLE loop measure restricted to a fixed annulus, with rate function given precisely by the loop Loewner energy.

The two works also differ in their treatment of conformal welding. Hughes establishes continuity of the normalized welding solution in a Hölder topology and obtains large deviation principles for both parametrized and unparametrized loops in the uniform topology. Following the strategy developed in our previous work \cite{wedges}, we establish a localized stability theorem for conformal welding at finite-rate configurations. This suffices to obtain the large deviation principle for unparametrized loops in the spherical Hausdorff topology.

\Needspace{9\baselineskip}
\phantomsection\addcontentsline{toc}{subsection}{\protect\numberline{}Proof Strategy}
\medskip
\noindent\textbf{Proof Strategy.}
Our proof proceeds in three steps.

\par\medskip
\Needspace{5\baselineskip}
\noindent\textbf{Step 1. Joint LDP for unit-boundary-length weight-2 quantum disks}\par\nopagebreak
\begin{proofsteps}
\item[Step 1.1.] Temporarily set aside the unit boundary length condition and establish an LDP for the underlying field in the strip representation of a weight-2 quantum disk.
\item[Step 1.2.] Still without imposing the unit boundary length condition, extend the LDP to a joint LDP for the field, area measure, and boundary length measure. At every finite-rate configuration, both measures are uniquely determined by the limiting classical field.
\item[Step 1.3.] Impose the unit boundary length condition, which amounts to reweighting the underlying field and normalizing its boundary length. Establish the joint LDP under this change of measure.
\end{proofsteps}

\par\medskip
\Needspace{7\baselineskip}
\noindent\textbf{Step 2. From quantum disks to SLE loops}\par\nopagebreak
\noindent By the conformal welding theorem of Ang–Holden–Sun, the SLE loop measure restricted to a fixed annulus can be represented as a weighted welding of two independent unit-boundary-length weight-2 quantum disks.\par\nopagebreak
\begin{proofsteps}
\item[Step 2.1.] Subsequential compactness. Establish exponential tightness of the disk data and suitable uniform bounds on the boundary length measures. Under appropriate geometric restrictions, this allows us to extract subsequential limits of the welding maps and interface loops whenever the disk data converge to a finite-rate configuration. A priori, these limits may depend on the choice of subsequence.
\item[Step 2.2.] Boundary length matching in the limit. Show that the boundary length-matching condition defining quantum conformal welding passes to the limit. In particular, every subsequential limit of the welding maps matches the boundary length measures induced by the limiting classical fields.
\item[Step 2.3.] Uniqueness of subsequential limits. Show that the limiting maps satisfying the boundary length-matching condition necessarily solve the classical conformal welding problem. By uniqueness of classical conformal welding, together with a three-point normalization, all subsequences yield the same limiting welding maps and interface loop for a given limiting input.
\item[Step 2.4.] Incorporate the welding weight and project onto the interface loop to obtain the large deviation upper and lower bounds for the restricted SLE loop measure.
\end{proofsteps}

\par\medskip
\Needspace{5\baselineskip}
\noindent\textbf{Step 3. Identification of the rate function}\par\nopagebreak
\begin{proofsteps}
\item[Step 3.1.] Establish a variational identity relating the two disk actions, the welding weight, the sphere action, and the loop Loewner energy.
\item[Step 3.2.] Minimize the resulting action functional over the ambient sphere field using Onofri's inequality.
\item[Step 3.3.] Compute the normalization constant and conclude that the rate function is exactly the loop Loewner energy.
\end{proofsteps}

\Needspace{6\baselineskip}
\phantomsection\addcontentsline{toc}{subsection}{\protect\numberline{}Outline}
\medskip
\noindent\textbf{Outline.}
The three parts of the paper correspond to the three main theorems.

\smallskip\noindent
\emph{Part~\ref{part:disk}} proves Theorem~\ref{disk:thm:main}.
Section~\ref{disk:sec:raw} establishes the joint LDP for the strip
field and its two measures before fixing the perimeter.
Section~\ref{disk:sec:moments} bounds the moments of the perimeter
weight when both marked arcs carry a positive fraction of the length.
Section~\ref{disk:sec:reflection} uses the reflection coefficient to
compute the normalizing constant and the Mellin transform of the area.
Section~\ref{disk:sec:tilt} implements the change of measure at unit
perimeter. Section~\ref{disk:sec:gauge} passes to the quantum-thirds
gauge and removes the auxiliary mark. Section~\ref{disk:sec:identify}
identifies the disk action and its unique minimizer.
Section~\ref{disk:sec:scalar} restores the original arc lengths and
computes the joint rate for these lengths and the total area.

\smallskip\noindent
\emph{Part~\ref{part:welding}} proves Theorem~\ref{weld:thm:stability}.
Section~\ref{weld:sec:trace} pairs the boundary traces of the maps
with the varying length measures in quantum length coordinates.
Section~\ref{weld:sec:collapse} uses the two area bounds to rule out
constant limiting maps. Section~\ref{weld:sec:coverage} upgrades
almost-everywhere boundary matching to a conformal welding of the
sphere. Section~\ref{weld:sec:convergence} proves convergence of the
loops and measures and establishes uniqueness in fixed coordinates.
Section~\ref{weld:sec:ambient} constructs the ambient field from the
two limiting fields. Section~\ref{weld:sec:prob} proves the exponential
estimates needed to impose the boundary Sobolev bound.

\smallskip\noindent
\emph{Part~\ref{part:loop}} proves Theorem~\ref{loop:thm:main}.
Section~\ref{loop:sec:gauge} identifies the loop marginal in the
embedding fixed by three area marks. Section~\ref{loop:sec:anchored}
uses the marks to prove stability before imposing the annulus
restriction, as required for the lower bound.
Section~\ref{loop:sec:partition} controls the area weight and proves
compactness of the sublevel sets of the weighted action.
Section~\ref{loop:sec:action} decomposes this action into the loop
energy, the sphere action and a constant, and minimizes over the
sphere field. Section~\ref{loop:sec:boundary} approximates loops
touching either boundary circle by loops in the open annulus with
convergent energies. Section~\ref{loop:sec:bounds} proves the weighted
large deviation bounds and evaluates the normalizer.
Section~\ref{loop:sec:completion} proves goodness and deduces the LDP
for the normalized loop measure. Section~\ref{loop:sec:restriction-dependence}
treats further geometric restrictions and the choice of sphere cutoff.

\smallskip\noindent
Appendix~\ref{app:trace} proves the sharp trace inequality on the disk
and characterizes equality.

\medskip
\noindent\textbf{Acknowledgment.} The authors would like to thank Nina Holden for her helpful discussions. Both authors are supported through the Henry Mitchell MacCracken Fellowship program by New York University as doctoral students. 

\medskip
\noindent\textbf{AI Disclosure.} All the mathematical ideas in the work are provided by the authors. We used ChatGPT 6.1 Sol during the preparation of the paper for proofreading, editing, and content critique. We have also used ChatGPT 6.3 Sol to correct several errors, which do not impact the overall proof strategy.

\clearpage
\tableofcontents
\clearpage

\addtocontents{toc}{\protect\setcounter{tocdepth}{1}}
\part{The unit-total-boundary disk LDP}\label{part:disk}
\noindent
We prove Theorem~\ref{disk:thm:main}. At $W=2$ the power of the perimeter in the unit-length law differs
by just one from the boundary moment threshold $4/\gamma^2$
(see \cite[(1.5)]{RZinterval} for the interval chaos).
We first keep the
two boundary lengths separate. Requiring each arc to carry a fixed positive fraction of the
perimeter lets us split the power between the two sides.
The opposite-side covariance is nonpositive conditional on the radial
path. This gives a moment of order strictly greater than one for the
restricted weight, uniformly on the logarithmic scale. The second
mark is auxiliary, so the restriction disappears when we forget it.

\section{Raw strip input}\label{disk:sec:raw}

Write $\Sstrip=\R\times(0,\pi)$.
Let $(U_n)_{n\ge1}$ be independent centered stationary
Ornstein--Uhlenbeck processes with the covariances below. The
lateral part $X^\perp$ of the Neumann Gaussian free field has cutoffs
\[
 X^\perp_N(t,\theta)=\sum_{n=1}^N\sqrt{2/n}\,U_n(t)\cos(n\theta),
 \qquad \E[U_n(t)U_n(s)]=e^{-n|t-s|}.
\]
Let $R_\gamma$ be the independent two-sided variance-two Brownian radial
process with drift $-2/\gamma+\gamma/2$, conditioned to be nonpositive
on each half-line and started from its entrance law at zero.
This is the radial part of the strip construction at weight $2$
before adding the independent constant
\cite[Definition 2.1]{AHSdisk}. Write
$\widehat h_\gamma=R_\gamma+X^\perp$ and let $\PP$ be the fixed Gaussian
input law in the Pitman representation. Define
\[
 Z_j=\int_\R e^{\gamma R_\gamma(t)/2}
                   :e^{\gamma X^\perp(t,j)/2}:\dd t,\quad j=0,\pi,
 \qquad T=Z_0+Z_\pi,\qquad V=Z_0/T .
\]
Colons denote Wick ordering of the lateral field alone. Thus a
regularized $:e^{aX}:$ means $\exp(aX-a^2\E[X^2]/2)$.
We use the circle and semicircle average conventions of
\cite[Section 2.1]{AHS}. In the strip the lateral Wick
measure on the boundary agrees with the canonical boundary length.
Let $Z_{j,N}$ denote the corresponding cutoff mass.

The reference radial and lateral finite-rate domain consists of
\[
 \begin{gathered}
 r\in AC_{\mathrm{loc}}(\R),\quad r(0)=0,\quad r\le0,\quad
 r'+2\sgn\in L^2(\R),\\
 v\in H^1(\Sstrip),\qquad \int_0^\pi v(t,\theta)\dd\theta=0.
 \end{gathered}
\]
Its rate is
\begin{equation}\label{disk:eq:rawrate}
 I(r,v)=\frac14\int_\R|r'+2\sgn|^2\dd t
                   +\frac1{4\pi}\int_{\Sstrip}|\nabla v|^2\dd^2z.
\end{equation}
For a deterministic $\varphi=r+v$ define
\[
 \LL_j(\varphi)=\int_\R e^{\varphi(t,j)/2}\dd t,\quad
 \mathcal T(\varphi)=\LL_0(\varphi)+\LL_\pi(\varphi),\quad
 \mathcal A(\varphi)=\int_{\Sstrip}e^\varphi\dd^2z .
\]

Fix
\[
 \chi(z)=\frac{e^z-i}{e^z+i}:\Sstrip\longrightarrow\D .
\]
Use $\chi$ to compactify the strip to a closed disk. Its two horizontal
ends are two distinct boundary points. Boundary and area measures are
pushed forward under this fixed map when specifying weak measure
topologies.

\paragraph{Canonical area convention.}
Bulk GMC here means circle-average quantum area, rather than
full Wick chaos alone. Its Fourier realization is
\begin{equation}\label{disk:eq:canonical-bulk}
 \widehat\mu_{\gamma,N}(dt\,d\theta)
 = e^{\gamma R_\gamma(t)}(2\sin\theta)^{-\gamma^2/2}
                 :e^{\gamma X_N^\perp(t,\theta)}:\,dt\,d\theta.
\end{equation}
The lateral tested mass obtained by omitting the radial factor and
integrating a test $b$ over $Q$ is denoted
$\widehat A_{\gamma,N;Q}(b)$ below. The normalization follows from
\begin{equation}\label{disk:eq:variance}
 \begin{aligned}
 \E[(X_\epsilon^\perp(t,\theta))^2]
  &=\log(1/\epsilon)-\log(2\sin\theta)+o(1),
       &&0<\theta<\pi,\\
 \E[(X_\epsilon^\perp(t,j))^2]
  &=2\log(1/\epsilon)+o(1),&&j=0,\pi.
 \end{aligned}
\end{equation}
The boundary Wick measures therefore already have canonical
normalization. The bulk angular factor tends to one in the
semiclassical limit but must be retained in every finite-$\gamma$
area identity, including the inverse-gamma and normalizer formulas.

Let $H_{\rm Neu}^{-s}(0,\pi)$ be the space defined by the
orthonormal cosine basis with squared norm
$\sum_{n\ge0}(1+n^2)^{-s}|v_n|^2$. We write $P_N$ for projection
onto the first $N$ nonconstant modes.

\begin{lemma}[Unweighted endpoint graph LDP]\label{disk:lem:raw}
At $W=2$, the scaled radial and lateral fields, their two boundary GMC
measures and lengths, and the bulk GMC measure and total area have a
good exponentially tight joint LDP. The radial topology is locally
uniform, the lateral topology can be
$C_{\mathrm{loc}}(\R;H_{\rm Neu}^{-s}(0,\pi))$, and measure topologies are weak
on the compactification just described. Its rate is \eqref{disk:eq:rawrate}
on the classical graph
\[
 \nu_j=e^{(r+v)(t,j)/2}\dd t,\qquad
 \mu=e^{r+v}\dd^2z,
\]
where area gives no mass to the boundary and each length measure
gives no mass to the two ends. The rate is infinite off this graph.
All graph maps are continuous on raw-rate sublevels.

For each $0<c<4$, the conditional boundary moments at
$q_\gamma(c)=1+c/\gamma^2$ satisfy, uniformly in Fourier cutoff,
\begin{equation}\label{disk:eq:conditional}
 \|Z_{j,N}\|_{L^{q_\gamma(c)}(X^\perp\mid B)}
       \le C_c(1+\|\gamma B\|_*)^4 .
\end{equation}
Here $B$ and $\|\cdot\|_*$ are defined in step 1. The estimate
holds for all sufficiently small $\gamma$ depending on $c$, including
$N=\infty$, and $\E e^{\epsilon\|B\|_*^2}<\infty$ for some
$\epsilon>0$.
\end{lemma}
\begin{proof}

\emph{1. Gaussian input and the radial map.}
Define the separable weighted Brownian space
\[
 \mathcal B=\{u\in C(\R):u(0)=0,\ 
       u(t)/(1+|t|)^{3/4}\to0\},\qquad
 \|u\|_*=\sup_t |u(t)|/(1+|t|)^{3/4}.
\]
Let $B$ have independent variance-two Brownian halves, and on each
half-line put
\[
 d_\gamma(u;\sigma t)=u(\sigma t)-(2-\gamma^2/2)t
 -2\sup_{0\le a\le t}\{u(\sigma a)-(2-\gamma^2/2)a\},
 \quad t\ge0,\quad \sigma=\pm1 .
\]
The drifted Pitman identity gives
$\gamma R_\gamma=d_\gamma(\gamma B)$ in law.
For the constants, let $Y_t=2\sup_{a\le t}B_a-B_t$ on the positive
half-line. Under zero drift this is a three-dimensional Bessel
process in variance-two time, and $B_t$ given $(Y_s)_{s\le t}$ is
uniform on $[-Y_t,Y_t]$ \cite{RP}. A drift $-\lambda$, $\lambda>0$,
on $B$ therefore changes the law of $Y$ up to time $t$ by
\[
 e^{-\lambda^2t/4}
 \frac{\sinh(\lambda Y_t/2)}{\lambda Y_t/2}.
\]
The resulting generator on $(0,\infty)$ is
$\partial_x^2+\lambda\coth(\lambda x/2)\partial_x$.
This is the Doob transform of Brownian motion with drift $\lambda$
killed at zero by its survival probability $1-e^{-\lambda x}$,
with the entrance law obtained at $x=0$. Negate the process,
take $\lambda=2/\gamma-\gamma/2$, and scale by $\gamma$.
The same calculation applies independently on the other half-line.
On $[-L,L]$ the running supremum is $1$-Lipschitz for the
uniform norm, so $d_\gamma$ is $3$-Lipschitz in its input.
Changing the slope from $-2$ to $-2+\gamma^2/2$ increases the
supremum at time $|t|$ by a number in $[0,\gamma^2|t|/2]$.
Consequently $|d_\gamma(u;t)-d_0(u;t)|\le\gamma^2|t|/2$.
The Gaussian family $(\gamma B,\gamma X^\perp)$ on
$\mathcal B\times C_{\loc}(\R;H_{\rm Neu}^{-s})$ has good rate
\[
 I_G(u,v)=\tfrac14\int|u'|^2+
                         \tfrac1{4\pi}\int_{\Sstrip}|\nabla v|^2,
\]
for locally absolutely continuous $u$ with $u(0)=0$, $u'\in L^2$,
and zero-angular-mean $v\in H^1$. This follows from the scaled
Gaussian LDP \cite{DZ}. Indeed the increment second moment in the
angular space is bounded by
$C\sum_{n\ge1}n^{-1-2s}\min(1,n|h|)=O(|h|^\alpha)$ for
$0<\alpha<\min(1,2s)$. Gaussian higher moments give a continuous
version. In the expansion $v=\sum_{n\ge1}v_n(t)\cos(n\theta)$ the
covariance kernel of the $n$th coefficient is $2e^{-n|t|}/n$.
Its inverse is $(-\partial_t^2+n^2)/4$, so the half squared
Cameron--Martin norm is
$\frac18\sum_n\int(|v_n'|^2+n^2|v_n|^2)$, as asserted.
Brownian growth gives $B\in\mathcal B$ a.s., and Fernique's theorem
gives $\PP(\|\gamma B\|_*>K)\le C e^{-cK^2/\gamma^2}$.
All these Gaussian spaces are separable. The inclusion of the
lateral path space into $H^{-s}_{\loc}(\Sstrip)$ follows by
testing on compact rectangles and using
$H^s\hookrightarrow L^2_t H^s_\theta$ for interior tests.

\emph{2. Boundary moments and Fourier errors.}
On either boundary the covariance is
$C_N(t,u)=2\sum_{n\le N}e^{-n|t-u|}/n
 \le2\log^+(1/|t-u|)+C$.
For a unit interval and $|b|\le1$, Wick expansion at integer order
$q$ and the elementary collision estimate
\[
 \int_{I^q}\prod_{a<b}(1\wedge|t_a-t_b|)^{-\alpha}
 \le |I|\left(|I|+\frac2{1-\alpha q/2}\right)^{q-1},
 \qquad \alpha q/2<1,
\]
give a uniform $L^{1+c/\gamma^2}$ bound for boundary masses for
each $0<c<4$. The collision estimate follows by writing the product
as the product over $a$ of
$(\prod_{b\ne a}(1\wedge|t_a-t_b|)^{-\alpha q/2})^{1/q}$
and applying Hölder with $q$ equal exponents. Here
$\alpha=\gamma^2/2$ and $q=\lceil1+c/\gamma^2\rceil$, so
$\alpha q/2\to c/4<1$. The bounded covariance remainder contributes
at most $\exp(C\gamma^2 q)$ after the $q$th root. Lyapunov's
inequality now gives the stated order.
For small fixed $\gamma$, these bounds make the positive cutoff
martingales uniformly integrable and construct the limiting boundary
measures. The second-moment estimate on intervals of length $h$ is
$O(h^{2-\gamma^2/2})$. On a bounded interval the expected sum
of the squared masses of dyadic subintervals is therefore
$O(h^{1-\gamma^2/2})$. It tends to zero, which excludes atoms.
Removing finitely many independent modes multiplies the measure by
a strictly positive continuous density. The event of zero mass on
an interval is therefore a high-mode tail event. Its positive
preserved mean and the zero--one law prove full support.

For the approximation error we adapt the bulk Fourier cutoff
argument of \cite[Lemma 3.11]{FTarea} to the boundary.
Fix an even $k$ and $p>1$ with
$pkc<4(k-1)$, and use coefficient
$a^2=c/[4(k-1)]$ in $:e^{aX^\perp}:$.
The signed $k$-replica difference between two cutoffs has an
integrable majorant
$C\prod_{i<j}(1\wedge|t_i-t_j|)^{-2pa^2}$.
At each tuple of distinct times all mixed covariances tend to the
same limits, so the alternating sum of the $2^k$ terms tends to
zero. Integrating its absolute value gives convergence uniformly
over real deterministic $|b|\le1$. For the Gaussian Mehler
operator $T_\rho$ we have
\[
 T_\rho\bigl({:}e^{aX}{:}\bigr)={:}e^{\rho aX}{:},\qquad
 \|T_\rho F\|_q\le\|F\|_k
 \quad (q\ge k>1,\ \rho^2(q-1)\le k-1),
\]
by Gaussian integration and hypercontractivity \cite{Janson}.
With $\rho=\gamma/(2a)$ and $q=1+c/\gamma^2$ we have equality
in the parameter constraint. Thus the tested Fourier error is
bounded by $\epsilon_N\to0$ in $L^q$ for small $\gamma$.
The same conclusion holds after conditioning on any independent
choice of the bounded density, in particular on $B$.

The radial envelope, for small $\gamma$, is
\[
 e^{d_\gamma(u;t)/2}
 \le\min\{1,\exp(-|t|/2+C\|u\|_*(1+|t|)^{3/4})\}.
\]
Its unit-cell suprema sum to at most $C(1+\|u\|_*)^4$.
Indeed for $|t|\ge C'(1+\|u\|_*)^4$ the second bound is at most
$e^{-|t|/4}$, and there are at most $O((1+\|u\|_*)^4)$ other
cells. Minkowski's inequality gives \eqref{disk:eq:conditional}.
Summing only distant cells gives a tail bound tending to zero
uniformly for $\|u\|_*$ bounded.

\emph{3. Canonical bulk area, including angular collars.}
The bulk convention is \eqref{disk:eq:canonical-bulk}.
For the sharp moment threshold for bulk chaos near a boundary at
fixed $\gamma$, see \cite[Theorem 1]{Huang}. Here we need a bound
uniform as $\gamma\downarrow0$ with the moment order growing.
For a bounded full strip box $Q$ and $|b|\le1$, its lateral cutoff
mass has a uniform $L^{q_\gamma^A}$ bound, where
$q_\gamma^A=1+\gamma^{-2}$.
Indeed $G_{\perp,N}(z,w)\le2\log^+(1/|z-w|)+C$.
The two-dimensional collision estimate is
\[
 \int_{Q^q}\prod_{i<j}(1\wedge|z_i-z_j|)^{-\alpha}
 \le |Q|\left(|Q|+\frac{2\pi}{2-\alpha q/2}\right)^{q-1},
 \qquad \alpha q/2<2.
\]
Separate the weights $(2\sin\theta_i)^{-\gamma^2/2}$ by Hölder
with a fixed exponent $1<p<2$. At integer
$q=\lceil1+\gamma^{-2}\rceil$, the collision margin is
$p\gamma^2q<2$ for small $\gamma$.
The other Hölder factor consists of one-dimensional angular
integrals with exponent $\gamma^2p/[2(p-1)]<1$.
Taking $q$th roots gives a uniform bound.
The corresponding positive martingales construct the local area
measures. On each interior compact set a ball of radius $h$
has second moment $O(h^{4-2\gamma^2})$ by the covariance bound.
A covering by $O(h^{-2})$ balls gives atomlessness for small
$\gamma$. The independent-mode tail argument gives positive
mass on every interior open set. The positive continuous radial factors preserve these
properties. Thus the quantum-area marking kernels used later are
well defined.

For the bulk approximation take $k=4$, $p=5/4$, $p'=5$, and
$a=1/\sqrt3$. Use the fixed auxiliary-noise Wick chaos
$:e^{aX^\perp}:$, retaining the deterministic angular weight
$w_\gamma(\theta)=(2\sin\theta)^{-\gamma^2/2}$ at the
\emph{target} parameter $\gamma$. For $\gamma^2\le1/4$ there is
a constant $C$ such that
$w_\gamma\le C(1+(\sin\theta)^{-1/8})$.
The absolute fourth-replica kernels are bounded by the product
of these four angular weights and
$C\prod_{i<j}(1\wedge|z_i-z_j|)^{-2/3}$.
Hölder with $p,p'$ makes this integrable. The collision exponent
satisfies $pk/(k-1)=5/3<2$, and the angular exponent is
at most $5/8<1$. This is a single integrable majorant independent
of the target $\gamma$, the cutoffs, and the tested density.
Mixed cutoff covariances converge off the diagonals, and the
signed fourth-replica kernel cancels in the limit. Dominated
convergence is consequently uniform in $\gamma\le1/2$ and
$|b|\le1$.

The Mehler operator acts only on $X^\perp$, leaving
$w_\gamma$ and $b$ fixed. With $\rho=\gamma\sqrt3$,
$\rho^2(q_\gamma^A-1)=3=k-1$, so hypercontractivity transfers
this fourth-moment error to $L^{q_\gamma^A}$, where
$q_\gamma^A=1+\gamma^{-2}$. It gives
\[
 \sup_{|b|\le1}\|\widehat A_{\gamma;Q}(b)
              -\widehat A_{\gamma,N;Q}(b)\|_{L^{1+\gamma^{-2}}}
 \le\epsilon_{N,Q}\longrightarrow0 .
\]
If $Q_h=Q\cap\{\theta<h\text{ or }\pi-\theta<h\}$, the same
integrable fourth-replica majorant, restricted to $Q_h^4$, has
integral tending to zero as $h\downarrow0$. The identical Mehler
argument, now applied to the positive collar mass itself, proves
\begin{equation}\label{disk:eq:collar-norm}
 \sup_{\substack{N\in\mathbb N\cup\{\infty\}\\
                  0<\gamma\le\gamma_0,\ |b|\le1}}
 \|\widehat A_{\gamma,N;Q_h}(b)\|_{L^{q_\gamma^A}}
 \le a_Q(h),\qquad a_Q(h)\longrightarrow0.
\end{equation}
Here and in the Fourier-error bound a supremum over tests means
a bound on the norm for each test taken separately.
The limiting mass follows by martingale convergence and Fatou.
Thus the approximation controls angular collars, including those
touching the boundary insertions after compactification, without
using continuity of area in the distribution topology.

Conditioning on the radial path gives the full raw area. The
squared radial envelope bounds its whole-strip moment norm by
$C(1+\|\gamma B\|_*)^4$ and gives horizontal tails vanishing
uniformly on $\|\gamma B\|_*\le K$. Markov and the Brownian tail
bound therefore remove both the boundary and bulk horizontal
tails superexponentially, by first sending the box size to infinity
at fixed $K$, then sending $K$ to infinity.
To identify the normalization, put $z=t+\mathrm i\theta$,
$w=u+\mathrm i\phi$. The limiting covariance is the sum over
the two signs of
\[
 -\log\big|1-e^{-|t-u|+\mathrm i(\theta\pm\phi)}\big|.
\]
The term with the minus sign has the planar logarithmic
singularity. The reflected term on the diagonal is $-\log(2\sin\theta)$ in the interior.
On either boundary the two singularities agree. The reflected
semicircle average amounts to the full circle average of the
logarithm, whose regular constant on the unit circle is zero.
This proves \eqref{disk:eq:variance}. For the uniform cutoff
upper bound use
$\Re\sum_{n\le N}\xi^n/n\le \log^+(1/|1-\xi|)+C$ for $|\xi|\le1$,
by splitting at $|1-\xi|^{-1}$ and summing the tail by parts.
Averaging the logarithmic upper bound over circles or reflected
semicircles preserves it up to a constant, by the circle mean
formula for the logarithm. On compact interior sets, and separately
on each boundary line, the mixed second moments therefore converge
by dominated convergence for small $\gamma$. The Fourier and
circle-average measures agree there in $L^2$ against compactly
supported tests. Exhaustion and the tail bounds identify the full
measures, with the factor in \eqref{disk:eq:canonical-bulk}.

\emph{4. Deterministic graph approximation.}
On a Gaussian energy sublevel, $d_0(u;t)\le
-2|t|+2\sqrt{I_G(u,0)|t|}$.
On a unit cell, write $D_N(v)$ for either
$\int e^{P_Nv}\dd^2z$ in the bulk or $\int e^{P_Nv/2}\dd t$
on one boundary. We claim that
\[
 \log D_N(v)\le \log C+I_G(0,v)
\]
uniformly in the cell and $N$. Indeed at fixed $N$ the cutoff
functional on $\gamma X^\perp$ tends locally uniformly to $D_N$
as a map of its scaled input. This follows by uniform convergence
of the finitely many modes on the cell and $L^1$ convergence of
the deterministic angular weight. For $0<d<D_N(v)$, the Gaussian
lower bound in a neighborhood of $v$ gives lower logarithmic
rate at least $-I_G(0,v)$ for exceeding $d$. The moment bound at
order $1+\gamma^{-2}$ gives upper rate at most $\log(C/d)$.
Let $d\uparrow D_N(v)$. Applying the result to fixed multiples
of $v$ and then Fatou to the projections gives uniform local
exponential integrability of all fixed orders on energy sublevels.

The Fourier errors of deterministic profiles satisfy
\[
 \|v-P_Nv\|_{L^2(\Sstrip)}
 \le(N+1)^{-1}\|v_\theta\|_2,\qquad
 \|(v-P_Nv)(\cdot,j)\|_{L^2(\R)}
 \le C N^{-1/2}\|v_\theta\|_2.
\]
Uniform exponential bounds and
$|e^x-e^y|\le|x-y|(e^x+e^y)$ turn these into uniform local $L^1$
errors for the exponential graphs. Hölder removes deterministic
angular collars, and radial decay removes deterministic horizontal
tails. These arguments prove graph continuity on energy sublevels.

\emph{5. A single spatial approximation in the weak topology.}
Let $\mathsf{K}=\overline\D$, with
measures pushed forward by $\chi$, and choose a countable
supremum-norm dense family $(g_j)_{j\ge1}$ in the real-valued unit
ball of $C(\mathsf{K})$, including $g_1=1$. For positive finite measures put
\[
 d_{\mathcal M}(\alpha,\beta)
 =\sum_{j\ge1}2^{-j}
       (|\alpha(g_j)-\beta(g_j)|\wedge1).
\]
This metric induces the weak topology. Convergence of the constant
test bounds the masses, and density then gives all continuous
tests. Use the sum of three such metrics for the two boundary
measures and the area measure, denoted $D_{\mathcal M}$.
Only finitely many tested errors are needed at any fixed metric
threshold. In particular we never take a random supremum over
all bounded tests, which would incorrectly require total-variation
approximation of singular GMC by smooth densities.

Here are the stochastic estimates needed for those tests. Write
$H_K=\{\|\gamma B\|_*\le K\}$ for a numerical bound $K>0$.
For every fixed $c\in(0,4)$, uniformly in small $\gamma$,
\begin{align}
 \|\nu_{j,\gamma}(|t|>T)\|_{L^{q_\gamma(c)}(X^\perp\mid B)}
 &\le a_K^\partial(T), & B\in H_K,\nonumber\\
 \|\widehat\mu_\gamma(|t|>T)\|_{L^{q_\gamma^A}(X^\perp\mid B)}
 &\le a_K^A(T), & B\in H_K,\label{disk:eq:spatial-tails}
\end{align}
where both right-hand sides tend to zero as $T\to\infty$.
These are the unit-cell sums of the radial envelopes in steps 2
and 3. On a fixed box $Q_T=[-T,T]\times(0,\pi)$ the angular
collar error is bounded by $a_{Q_T}(h)$ from
\eqref{disk:eq:collar-norm}, since $e^{d_\gamma}\le1$.
The boundary and bulk Fourier errors for each tested mass are
bounded, conditionally on $B$, by
$\epsilon_{T,N}^\partial\to0$ in $L^{q_\gamma(c)}$ and
$\epsilon_{T,N}^A\to0$ in $L^{q_\gamma^A}$.
For example, the tested area density is
$e^{d_\gamma(\gamma B;t)}g_j(\chi(t,\theta))$,
of absolute value at most one and independent of $X^\perp$.
Thus the uniform-test estimates apply after conditioning, even
though this density depends on $\gamma$ and on the radial path.

For any tail or collar error with conditional norm $a$ and
moment order $1+c_0/\gamma^2$, Markov and the Gaussian tail give
\begin{equation}\label{disk:eq:spatial-error}
 \limsup_{\gamma\downarrow0}\gamma^2\log
 \PP(|\text{error}|>\eta)
 \le\max\{c_0\log(a/\eta),-c_B K^2\},
\end{equation}
where $c_0=c$ for boundary errors and $c_0=1$ for area errors.
The Brownian term is omitted for local Fourier and collar errors,
whose conditional bounds are uniform in the radial path.
First enlarge the horizontal box at fixed $K$, then send
$K\to\infty$. This proves the required superexponential tail
removal. On each fixed box send the collar width to zero and
then the Fourier cutoff to infinity. The order is legitimate
because every preceding box and collar is fixed when applying
its local error estimate. Bounds on the full box also control
its interior restriction.

For precision this yields one sequence of continuous classical
maps. Let $T_n\uparrow\infty$, $h_n\downarrow0$, and
$N_n\uparrow\infty$ be chosen as follows. At stage $n$ keep
only the first $J_n$ tests, with $2^{-J_n}<1/(10n)$.
Set $\eta_n=1/(100nJ_n)$. Choose a Brownian norm bound with complement logarithmic rate
less than $-10n$. Choose $T_n$, then $h_n$, then $N_n$, large
or small enough that the finitely many errors in
\eqref{disk:eq:spatial-error}, at threshold $\eta_n$, all have
logarithmic upper rate less than $-10n$.
Require also that each deterministic tail, collar and projection
error is less than $1/(10n)$ on $\{I_G\le n\}$. Step 4 allows
these additional requirements. All sequences can be made monotone.
Define $F_n(u,v)$ to be the two measures with densities
\[
 \one_{[-T_n,T_n]}(t)
       e^{(d_0(u;t)+P_{N_n}v(t,j))/2}\,dt,
       \qquad j=0,\pi,
\]
and the area measure with density
\[
 \one_{\{|t|\le T_n,\ h_n\le\theta\le\pi-h_n\}}
       e^{d_0(u;t)+P_{N_n}v(t,\theta)}\,dt\,d\theta,
\]
all pushed forward by $\chi$. These are continuous maps into
weak measure space. The indicators describe fixed integration
domains and therefore do not obstruct continuity in $(u,v)$.

For fixed $n$, the actual finite-mode, finite-box random
approximations differ from $F_n(\gamma B,\gamma X^\perp)$
only by $d_\gamma-d_0$, the Wick subtractions, and the canonical
angular factor. On the retained interior box these corrections
converge uniformly to zero on compact Gaussian sets. Gaussian
exponential tightness makes their error superexponential for
this fixed $n$. Combining the preceding finite unions gives,
for $\mathbf M_\gamma=(\nu_{0,\gamma},\nu_{\pi,\gamma},
\widehat\mu_\gamma)$ and every $\eta>0$,
\begin{equation}\label{disk:eq:spatial-EGA}
 \lim_{n\to\infty}\limsup_{\gamma\downarrow0}\gamma^2\log
 \PP\bigl(D_{\mathcal M}(\mathbf M_\gamma,
             F_n(\gamma B,\gamma X^\perp))>\eta\bigr)=-\infty.
\end{equation}
The same sequence converges uniformly on every Gaussian-energy
sublevel to the classical measures of $d_0(u)+v$, by step 4.
The constant test retains the total masses, and all classical
measures give zero mass to the compactification boundary for
area and to the added ends for boundary length.

Apply the exponentially good approximation theorem
\cite[Theorem 4.2.23]{DZ} to the retained Gaussian input and
these continuous maps. It gives the full joint weak graph LDP,
with rate $I_G$ on that graph, and a good rate because the
limiting graph map is continuous on compact energy sublevels.
For completeness, exponential tightness in measure space also
follows directly. On $H_K$ the conditional moment norms of the
three total masses are bounded by $C(1+K)^4$, so Markov makes
their upper tails have arbitrarily negative logarithmic rate
as the mass bound grows. Then send $K\to\infty$. Positive
measures of bounded mass on the compact disk form a compact
set. Combine this fact with Gaussian exponential tightness.
The same construction retains the scaled fields with the measures.

\emph{6. Radial contraction.}
For $r=d_0(u)$ let
$m_\sigma(t)=\sup_{0\le a\le t}\{u(\sigma a)-2a\}$.
On either half-line, writing $w(t)=u(\sigma t)$, the running
maximum is locally absolutely continuous. Its derivative vanishes
off the record set and equals $w'-2$ a.e. where it is positive.
Thus $m_\sigma'(w'-m_\sigma')=2m_\sigma'$ a.e. Since
$\frac{d}{dt}r(\sigma t)+2=w'-2m_\sigma'$, expansion gives
\[
 \tfrac14\int_\R |u'|^2
 =\tfrac14\int_\R|r'+2\sgn|^2+
                         2\sum_{\sigma=\pm1}m_\sigma(\infty).
\]
Finite-energy $u$ is $O(\sqrt{|t|})$, so the record heights stabilize.
Conversely, for every admissible $r$, the path
$u(t)=r(t)+2|t|$ has zero running maxima and realizes the lower
cost. Contraction therefore gives exactly
\eqref{disk:eq:rawrate}. The uniform local bound on $d_\gamma-d_0$
identifies the actual radial laws. This completes the endpoint
graph proof. At no point in this proof is a bulk moment above
$4/\gamma^2$, or an unbalanced boundary tilt moment with coefficient
above $4$, required.
\end{proof}

\section{The balanced-mark moment estimate}\label{disk:sec:moments}

Fix $\delta\in(0,1/2)$ and define
\[
 B_\delta=\{\delta\le V\le1-\delta\},\qquad
 p_\gamma=4/\gamma^2-1,\qquad
 W_{\gamma,\delta}=T^{p_\gamma}\one_{B_\delta}.
\]

\begin{lemma}[Mixed boundary moments]\label{disk:lem:mixed}
For each integer $k\ge1$ and a fixed radial path, whenever the individual
moments are finite,
\[
 \E[Z_0^kZ_\pi^k\mid B]
 \le \E[Z_0^k\mid B]\E[Z_\pi^k\mid B].
\]
The same inequality holds at common Fourier cutoff $N$.
\end{lemma}
\begin{proof}
At common cutoff the cross-covariance is
\[
 C_N^{0,\pi}(t,s)
    =2\sum_{n=1}^N\frac{(-1)^n e^{-n|t-s|}}n\le0.
\]
To see the sign, group consecutive terms $-(q^{2j-1}/(2j-1))
+q^{2j}/(2j)$, where $q=e^{-|t-s|}$. Each pair is nonpositive,
and an unpaired final term is negative. Its limit is
$-2\log(1+e^{-|t-s|})$.

Expand $Z_{0,N}^kZ_{\pi,N}^k$ as a $2k$-fold integral. Wick
self-variances cancel. Every cross-boundary factor is
$\exp(\gamma^2 C_N^{0,\pi}/4)\le1$. Dropping them leaves the product
of the two same-boundary replica integrals. The radial density is fixed
under conditioning. For almost every radial input the cutoff
masses are the conditional expectations of the limiting masses
given the retained modes. This follows from uniform integrability
on bounded intervals and the integrable radial envelope on the
tails. Thus, whenever the individual $k$th moments are finite,
conditional martingale convergence holds in $L^k$ on each side.
Fatou on the product gives the limiting inequality.
\end{proof}

\begin{lemma}[Moment bound for the balanced weight]\label{disk:lem:margin}
For every fixed $1<b<2$,
\begin{equation}\label{disk:eq:balanced-higher-moment}
 \limsup_{\gamma\downarrow0}\gamma^2
             \log\E[W_{\gamma,\delta}^{\,b}]\le C_{b,\delta}<\infty.
\end{equation}
The bound holds uniformly at all common Fourier cutoffs, with
$T,V$ replaced by their cutoff versions. In particular one may
fix $b=3/2$ and use \eqref{disk:eq:conditional}
with $c=7/2$. No moment at or above the single-boundary threshold
$4/\gamma^2$ occurs.
In particular $0<\E W_{\gamma,\delta}<\infty$ for all sufficiently
small $\gamma$.
\end{lemma}
\begin{proof}
On $B_\delta$, $Z_0,Z_\pi\ge\delta T$, hence
\[
 T^{bp_\gamma}\one_{B_\delta}
 \le\delta^{-bp_\gamma}(Z_0Z_\pi)^{bp_\gamma/2}.
\]
Set $a_\gamma=bp_\gamma/2$ and $k_\gamma=\lceil a_\gamma\rceil$.
For small $\gamma$, $k_\gamma\ge1$ and
$\gamma^2k_\gamma\to2b<4$.
Choose $c$ with $2b<c<4$ and put
$M(B)=C_c(1+\|\gamma B\|_*)^4$. Conditional Lyapunov,
Lemma~\ref{disk:lem:mixed}, and \eqref{disk:eq:conditional} give
\[
 \begin{split}
 \E[(Z_0Z_\pi)^{a_\gamma}\mid B]
 &\le\big(\E[Z_0^{k_\gamma}Z_\pi^{k_\gamma}\mid B]\big)^{a_\gamma/k_\gamma}\\
 &\le M(B)^{2a_\gamma}=M(B)^{bp_\gamma}.
 \end{split}
\]
Thus $\E W_{\gamma,\delta}^b\le
\E[\delta^{-bp_\gamma}M(B)^{bp_\gamma}]$.
Enlarge $C_c$ so it is at least one. Choose a fixed $a_F>0$
with $F:=\E e^{a_F\|B\|_*^2}<\infty$, and put
\[
 D_b=\sup_{x\ge0}\{16b\log(1+x)-a_Fx^2\}<\infty.
\]
Since $\gamma^2bp_\gamma\le4b$, pointwise with
$x=\|\gamma B\|_*$,
\[
 \delta^{-bp_\gamma}M(B)^{bp_\gamma}
 \le\exp\!\left(\frac{4b\log(C_c/\delta)+D_b}{\gamma^2}\right)
        e^{a_F\|B\|_*^2}.
\]
Integration proves \eqref{disk:eq:balanced-higher-moment} with
$C_{b,\delta}=4b\log(C_c/\delta)+D_b$, uniformly in cutoff.
For $b=3/2$, the replica order satisfies
$\gamma^2k_\gamma\to3<7/2<4$, giving the asserted concrete
choice. Positivity and the finite normalizer can alternatively
be read directly from
Proposition~\ref{disk:prop:reflection}, independently of any LDP.
\end{proof}

\begin{corollary}[Spatial errors survive the balanced tilt]
\label{disk:cor:tilted-spatial}
Under the probability law $Q_{\gamma,\delta}$ defined below,
the spatial approximation \eqref{disk:eq:spatial-EGA} remains
exponentially good. More generally, if
$\limsup_{\gamma\downarrow0}\gamma^2\log\PP(E_\gamma)=-\infty$,
then the same holds with $Q_{\gamma,\delta}$ in place of $\PP$.
Raw exponential tightness transfers to the tilted law.
\end{corollary}
\begin{proof}
For every event $E_\gamma$, Hölder gives
\[
 Q_{\gamma,\delta}(E_\gamma)
 \le\frac{(\E W_{\gamma,\delta}^b)^{1/b}}
             {\E W_{\gamma,\delta}}
             \PP(E_\gamma)^{1-1/b}.
\]
By Proposition~\ref{disk:prop:reflection}, the denominator has
logarithmic rate $4\log(2\pi)$. Consequently
\[
 \limsup_{\gamma\downarrow0}\gamma^2\log Q_{\gamma,\delta}(E_\gamma)
 \le \frac{C_{b,\delta}}b-4\log(2\pi)
 +(1-1/b)\limsup_{\gamma\downarrow0}\gamma^2\log\PP(E_\gamma).
\]
Apply this to each spatial error event and then send its
approximation index to infinity. The same inequality applied
to complements of raw exponentially tight compact sets proves
the last assertion. No higher bulk moment under the tilted law
has been assumed or used.
\end{proof}

\begin{remark}
The hypothesis of superexponential decay matters. The unique zero
of the raw rate has $r(t)=-2|t|$, $v=0$ and $T=4$. For any
$4<c<2\pi$, goodness and the closed-set upper bound imply
$\limsup_{\gamma\downarrow0}\gamma^2\log\PP(T\ge c)<0$.
Yet \eqref{disk:eq:exact-raw-normalizer} gives
\[
 Q_{\gamma,\delta}(T<c)\le
 \frac{c^{p_\gamma}}{\E W_{\gamma,\delta}}\longrightarrow0.
\]
Thus a raw event with strictly negative logarithmic rate can become
typical under the tilt.
\end{remark}

\section{Exact endpoint input from reflection coefficients}
\label{disk:sec:reflection}

The weight parameter $W$ in \cite[Definition 2.9]{ARS} and
the charge $\beta$ in \cite[Definition 2.15]{ARSZ} are related by
$\beta=Q+\gamma/2-W/\gamma$. In particular $W=2$ gives $\beta=\gamma$.
We index $\mathcal M^{\rm disk}_2$ by weight throughout.
The boundary reflection coefficient gives the perimeter density,
and the area law follows from \cite{ARS}.

\begin{proposition}[Exact raw normalizer and scalar Mellin transform]
\label{disk:prop:reflection}
Put $m=4/\gamma^2$, $p=m-1$ and
$b_\gamma=(4\sin(\pi\gamma^2/4))^{-1}$. With precisely the raw
strip normalization used here,
\begin{equation}\label{disk:eq:exact-raw-normalizer}
 N_\gamma:=\E T^p
 =\frac{(2\pi)^{m-1}}
 {(1-\gamma^2/4)\Gamma(1-\gamma^2/4)^m},\qquad
 \E W_{\gamma,\delta}=(1-2\delta)N_\gamma.
\end{equation}
If $\widehat A$ denotes the raw total area, then, for real $q<m$
and $u,v>-1$,
\begin{equation}\label{disk:eq:exact-raw-mellin}
 \frac{\E[T^p(\widehat A/T^2)^qV^u(1-V)^v]}{N_\gamma}
 =b_\gamma^q\frac{\Gamma(m-q)}{\Gamma(m)}
   \frac{\Gamma(u+1)\Gamma(v+1)}{\Gamma(u+v+2)}.
\end{equation}
In particular, independently of any field LDP,
\[
 \lim_{\gamma\downarrow0}\gamma^2\log\E W_{\gamma,\delta}
 =4\log(2\pi).
\]
\end{proposition}
\begin{proof}
Disintegration of $(\gamma/2)e^{(\gamma-Q)c}\dd c$ by
$L=e^{\gamma c/2}T$ gives the perimeter density
$N_\gamma L^{-m}\dd L$ of $\mathrm{QD}_{0,2}$.
Its coefficient is explicitly evaluated in
\cite[Lemma 3.2, equation (3.4)]{ARS}, using the boundary-only
reflection coefficient of Remy and Zhu \cite[Theorem 1.8]{RZ}.
This proves the first identity in
\eqref{disk:eq:exact-raw-normalizer}. At $L=1$ the raw law is
weighted by $T^p/N_\gamma$ and its area becomes $\widehat A/T^2$.
By \cite[Proposition 2.2]{AHS}, conditional on the disk and the
first mark, $V$ is uniform. It is therefore independent of the
rooted surface under this weighted law. By the area law of Ang and
Gwynne \cite[Theorem 1.2]{AG}, the area has the inverse gamma law
with shape $m$ and scale $b_\gamma$. Indeed the scale
in \cite[Theorem 2.12]{ARS} is $1/(2a^2\sin^2(\pi\gamma^2/4))$,
and \cite[Theorem 1.3]{ARS} gives $a^2=2/\sin(\pi\gamma^2/4)$.
Taking its Mellin transform and
the beta integral proves \eqref{disk:eq:exact-raw-mellin} and the
balanced normalizer. Finally
$\log\Gamma(1-\gamma^2/4)=O(\gamma^2)$ gives the asserted limit.
These steps use exact finite-$\gamma$ laws, not the graph LDP.
\end{proof}

\begin{remark}[Reflection coefficients]
The bulk-and-boundary coefficient in \cite{ARSZ} is defined by
regularization and meromorphic continuation. For small $\gamma$ the
charge $\beta=\gamma$ lies outside its initial range $(2/\gamma,Q)$.
With unit bulk cosmological constant and $\mu_1,\mu_2>0$, the
positive-integral formula at this charge is, for integers $n>m$,
\[
 (-1)^n\partial_{\mu_1}^n R_{\mu_1,\mu_2}(\gamma)
 =p\,\mathcal M^{\rm disk}_2(2)
    [L_1^n e^{-A-\mu_1L_1-\mu_2L_2}].
\]
Here $A,L_1,L_2$ refer to the area and two arc lengths before
fixing the perimeter, with $L_1$ paired with $\mu_1$.
The coefficient is $2(Q-\gamma)/\gamma=p$.
See \cite[equation (3.59) and Lemma B.5]{ARSZ}, where the measure
on the right is indexed by the charge $\gamma$. At removable
singularities one takes the continued derivative. Only the
boundary coefficient of \cite{ARS} is needed in
\eqref{disk:eq:exact-raw-normalizer}.
\end{remark}

\section{Balanced change of measure}\label{disk:sec:tilt}

Define
\[
 \frac{dQ_{\gamma,\delta}}{d\PP}
 =\frac{W_{\gamma,\delta}}{\E W_{\gamma,\delta}},
 \qquad
 \varphi_\gamma=\gamma\widehat h_\gamma-2\log T .
\]
Disintegrating the zero mode of $\mathcal M^{\rm disk}_2(2)$ gives
\[
 \frac{\gamma}{2}e^{(\gamma/2-2/\gamma)c}\dd c
   =L^{-4/\gamma^2}T^{4/\gamma^2-1}\dd L,\qquad
 L=e^{\gamma c/2}T.
\]
Thus $Q_{\gamma,\delta}$ is exactly the unit-total-boundary disk
law with its auxiliary arc fraction restricted to $[\delta,1-\delta]$.

On the raw finite-rate graph set
\[
 J(r,v)=I(r,v)-4\log\mathcal T(r+v),\qquad
 m_\delta=\inf_{\delta\le\LL_0/\mathcal T\le1-\delta}J.
\]

\begin{proposition}\label{disk:prop:tilt}
The raw enhanced variables under $Q_{\gamma,\delta}$ have a good LDP
with rate $J-m_\delta$ on the closed balanced graph, and infinity
otherwise. Moreover
\[
 \lim_{\gamma\downarrow0}\gamma^2\log\E W_{\gamma,\delta}
 =-m_\delta.
\]
\end{proposition}
\begin{proof}
Write $Y_\gamma$ for the raw enhanced variables of Lemma~\ref{disk:lem:raw}.
Use Lemma~\ref{disk:lem:margin} also for the wider window $B_{\delta/2}$.
A local raw-LDP lower bound at any point in the closed narrower window
gives
\[
 4b\log\mathcal T-I\le C_{b,\delta/2}.
\]
Hence on that narrower window
\[
 J\ge(1-b^{-1})I-C_{b,\delta/2}/b .
\]
Continuity and positivity of $\mathcal T$ on raw-rate sublevels now
make the constrained $J$-sublevels compact. The infimum is finite and
attained.

For weighted upper bounds, exponential tightness of the raw enhanced
variables and Hölder's inequality give
\[
 \E[W_{\gamma,\delta}\one_{\{Y_\gamma\notin K\}}]
 \le(\E W_{\gamma,\delta}^b)^{1/b}
             \PP(Y_\gamma\notin K)^{1-1/b}.
\]
The right side has arbitrarily negative logarithmic rate as the
compact raw exceptional probability is reduced. The part $T\le\eta$
is at most $\eta^{p_\gamma}$ for $\eta<1$, and can be removed.
On the remaining compact set the logarithmic weight converges
uniformly to $4\log\mathcal T$, and the balance constraint is closed.
More explicitly, partition the compact range of $\log T$ into
finitely many closed intervals of length at most $\xi$. On each
slice of the closed event and the balance window, bound the weight
by its supremum and use the raw closed-set upper bound. The error
in replacing that supremum by the value at any point of the slice
is at most $4\xi+o(1)$ on the logarithmic scale. Taking the
largest of the finitely many bounds and then letting $\xi$
decrease to zero gives the upper bound with cost $J$.

For the lower bound use raw neighborhoods of points with
$\delta<V<1-\delta$. A finite-rate point at either endpoint can be
approximated from this interior. Replace $v$ by
$v+\epsilon f(t)\cos\theta$, with a nonzero nonnegative smooth
compactly supported $f$. Increasing $\epsilon$ increases $\LL_0$ and
decreases $\LL_\pi$, so increases $V$ strictly. Either sign moves the
appropriate endpoint into the window. Energy, lengths, and all
enhanced coordinates converge as $\epsilon\to0$. This gives the lower
bound at every constrained finite-rate point. Taking the whole space
identifies the normalizer, and division yields the LDP. The same
Hölder estimate proves exponential tightness under the tilted law.
\end{proof}

On the deterministic graph write
$p(t)=\pi^{-1}\int_0^\pi\varphi(t,\theta)\dd\theta$ and
$v=\varphi-p$. Total-length normalization gives
\[
 p=r-2\log\mathcal T,\qquad p(0)=-2\log\mathcal T.
\]
Consequently the normalized unshifted action is
\begin{equation}\label{disk:eq:stripaction}
 \mathcal E_{\Sstrip}(\varphi)=
 \frac14\int_\R|p'+2\sgn|^2\dd t
 +\frac1{4\pi}\int_{\Sstrip}|\nabla v|^2\dd^2z+2p(0).
\end{equation}
The domain of this rate consists of the normalized graphs with
\[
 \mathcal T(\varphi)=1,\qquad
 \delta\le\LL_0(\varphi)\le1-\delta,\qquad
 p(t)\le p(0),\qquad p'+2\sgn\in L^2(\R),
\]
where $p$ is locally absolutely continuous and $v$ belongs to the
zero-angular-mean space in \eqref{disk:eq:rawrate}. On this domain
the raw preimage is unique, since $r=p-p(0)$ and
$\mathcal T(r+v)=e^{-p(0)/2}$. The normalization divides lengths
by $T$ and areas by $T^2$, and subtracts $2\log T$ from the scaled
field. These operations are continuous for $T>0$. The bound on
$T\le\eta$ above permits contraction by first cutting off at
$T\vee\eta$ and then letting $\eta\downarrow0$. Thus the normalized
rate is \eqref{disk:eq:stripaction} minus $m_\delta$ on this domain
and infinity elsewhere. The expression \eqref{disk:eq:stripaction}
itself is also defined without centering or normalization.

\section{The change of gauge}\label{disk:sec:gauge}

\begin{lemma}[Quantum quantiles and coordinate changes]\label{disk:lem:gauge}
On the positive normalized boundary measures, the thirds-gauge map is
continuous at every atomless full-support measure, including all
finite-rate measures above. The coordinate-change maps for scaled
fields converge continuously there as $\gamma\to0$. They are uniformly
nondegenerate on each compact finite-rate sublevel.
\end{lemma}
\begin{proof}
Push the source boundary to $\partial\D$ under $\chi$, and start its
positive cumulative mass at $\chi(-\infty)=-1$. If $\rho_n\Rightarrow\rho$
and $\rho$ is atomless, the cumulative functions converge uniformly.
To see this, partition the circle into finitely many arcs of arbitrarily small
$\rho$-mass and use monotonicity. Full support makes the limiting
cumulative strictly increasing. Bracketing therefore proves convergence
of the quantiles at $1/3$ and $2/3$. They and the fixed starting point
are distinct.

There is a unique disk automorphism $a_\rho$ taking this ordered
source triple to $(\zeta_0,\zeta_1,\zeta_2)$. The dependence on a
distinct triple is continuous, in the smooth topology on compact
interior sets and uniformly on the closed disk. Put
$f_\rho=a_\rho\circ\chi$ and $F_\rho=f_\rho^{-1}$.
Then $F_{\rho_n}\to F_\rho$ smoothly on interior compact sets.
Such source compact sets have images in a common compact subset of
the strip. Pullback is consequently jointly continuous for local
$H^{-s}$ fields. In fact the coordinate changes and their
inverses have uniform bounds of every fixed derivative order on
these compact sets, with Jacobians bounded away from zero.
Duality gives uniformly bounded pullbacks on local negative
Sobolev spaces. Approximation of a fixed distribution by smooth
functions then gives strong continuity.

The exact scaled-field map is
\[
 \psi_\gamma=
 \varphi_\gamma\circ F_{\rho_\gamma}
       +(2+\gamma^2/2)\log|F_{\rho_\gamma}'|.
\]
Its extra $\gamma^2/2$ term tends to zero smoothly on target compact
sets. Area and boundary measures are pushed forward by $f_{\rho_\gamma}$,
so weak measure convergence follows from uniform convergence of the
disk automorphisms. One may define generalized quantiles for arbitrary
positive measures and use a fixed default map when the triple is not
distinct. The extension is still continuous at each of the finite-rate
points in question.

Finally, on a compact finite-rate sublevel the three quantiles
have uniformly positive pairwise separations. To see the contraction
directly, the map with coefficient $2$ is continuous at every
finite-rate point. The closure of the inverse image of a closed set
can therefore add only points of infinite rate outside that inverse
image. At a finite-rate preimage of an open set, a whole neighborhood
maps into it. These two observations give the fixed-map LDP and
compactness of its rate sublevels. For the varying coefficient,
take a neighborhood of any given compact rate sublevel on which
the triples stay separated. Such a neighborhood exists by continuity
at each point of the sublevel. There the extra term tends to zero
uniformly in the local field metric. The complement has arbitrarily
negative upper logarithmic rate as the level grows. This proves
exponential equivalence with the fixed map.
\end{proof}

\begin{lemma}[The auxiliary mark does not change the target law]\label{disk:lem:forget}
After thirds-gauge reembedding and forgetting the auxiliary second
mark, the law under $Q_{\gamma,\delta}$ is exactly the unit-boundary
disk with one quantum-typical boundary root in its thirds gauge.
It is independent of $\delta$.
\end{lemma}
\begin{proof}
By \cite[Proposition 2.2 and Definition 2.3]{AHS}, given the
unmarked disk, the two marks are independent samples from its
normalized boundary measure. Given the disk and the first mark,
the cumulative length of the second is uniform on $(0,1)$ since
the measure is atomless and has full support. Hence the conditional
probability of the balance event equals $1-2\delta$ at almost every
rooted disk. More explicitly, let $\mathbb P_1$ be the normalized
unit-perimeter law before this restriction. For each bounded
measurable functional $H$ of the rooted disk,
\[
 \mathbb E_1[H\one_{B_\delta}]
  =\mathbb E_1[H\,\mathbb P_1(B_\delta\mid\text{rooted disk})]
  =(1-2\delta)\mathbb E_1 H .
\]
Dividing by $1-2\delta$ gives the rooted law under
$Q_{\gamma,\delta}$. The thirds gauge is a function of that disk,
so its law is unchanged. A fresh independent uniform variable will
supply the second mark of Theorem~\ref{disk:thm:main}.
\end{proof}

\clearpage
\section{Identification of the action and its normalization}\label{disk:sec:identify}

For $\psi\in H^1(\D)$ define
\[
 B_{\D}(\psi)=\frac1{4\pi}\int_\D|\nabla\psi|^2\dd^2z
                   +\frac1\pi\int_{\partial\D}\Tr\psi\,|dz|.
\]

\begin{lemma}[Strip-to-disk action identity]\label{disk:lem:action}
For a conformal bijection $f:\Sstrip\to\D$ and
$\varphi=\psi\circ f+2\log|f'|$,
\[
 \mathcal E_{\Sstrip}(\varphi)=B_{\D}(\psi).
\]
The left side is invariant under horizontal translation, so its radial
mean may be centered at any maximum.
\end{lemma}
\begin{proof}
Start with $f=\chi$ and smooth $\psi$. Put
$\beta=2\log|\chi'|=-2\log(\cosh t+\sin\theta)$.
It is harmonic, and on the two horizontal lines
$\partial_n\beta=2|\chi'|$. On the vertical ends
$\beta=-2|t|+2\log2+o(1)$ and its outward derivative tends to $-2$.
A direct expansion of \eqref{disk:eq:stripaction} gives
\[
 \mathcal E_{\Sstrip}(\varphi)=
 \lim_{T\to\infty}\left\{
 \frac1{4\pi}\int_{[-T,T]\times(0,\pi)}|\nabla\varphi|^2
                  +p(T)+p(-T)+2T\right\}.
\]
Green's formula for the cross term with $\beta$ produces the
boundary contribution
$\pi^{-1}\int_{\partial\D}\psi\,|dz|$.
Its two vertical-end contributions are
$-\psi(\chi(-\infty))-\psi(\chi(+\infty))$. These cancel the
corresponding radial-mean terms. Conformal invariance gives the
Dirichlet term.

For the constant term, Green's formula gives
\[
 \frac{1}{4\pi}\int_{[-T,T]\times(0,\pi)}|\nabla\beta|^2
 = 2T-4\log 2+o(1).
\]
Indeed, the two horizontal sides together contribute $-2\log2$
by $\int_\R\log(\cosh t)\operatorname{sech}t\dd t=\pi\log2$,
and the vertical sides contribute $2T-2\log2+o(1)$.
Adding the two endpoint means and $2T$ gives
$\mathcal E_{\Sstrip}(\beta)=0$.

Both sides, expressed as quadratic-plus-linear functionals of $\psi$,
are continuous on $H^1(\D)$. The left has this property by the
radial/lateral decomposition of $\psi\circ\chi$ and the trace estimate
on the fixed middle cross-section. Density removes smoothness.
Conversely, for a finite strip action the gradient of
$\varphi-\beta$ is square integrable. Indeed
$\nabla(\beta+2|t|)$ is bounded on a middle box and decays
exponentially at both ends. Thus the pullback by $\chi^{-1}$
has finite Dirichlet integral. Applying Poincaré's inequality on
concentric subdisks with the mean fixed on a common interior
subdisk and passing to the limit proves membership in $H^1(\D)$.

For a disk automorphism $a$, put $h=\log|a'|$. It is harmonic,
$\partial_n h=|a'|-1$, and
$\int_\T h|a'|\,|dz|=-\int_\T h\,|dz|$ by change of variables
and $|a'(0)|=|(a^{-1})'(0)|$. Green's formula gives
$B_\D(2h)=0$, while the mixed term replaces the boundary
integral of $\psi\circ a$ by that of $\psi$. Thus
$B_{\D}(\psi\circ a+2h)=B_{\D}(\psi)$.
Every $f$ equals $a\circ\chi$, which proves the identity.
Precomposing $f$ with any horizontal translation proves translation
invariance. This assertion concerns the action before centering.
\end{proof}

The sharp trace inequality of Lebedev and Milin \cite{LM} is
\begin{equation}\label{disk:eq:trace}
 \log\left(\frac1{2\pi}\int_{\partial\D}e^w|dz|\right)
 \le\frac1{4\pi}\int_\D|\nabla w|^2\dd^2z
             +\frac1{2\pi}\int_{\partial\D}\Tr w\,|dz|,
 \qquad w\in H^1(\D).
\end{equation}
For completeness, Appendix~\ref{app:trace} proves the inequality
and its equality cases. Taking $w=\psi/2$ at boundary length one
gives
\[
 B_{\D}(\psi)\ge-4\log(2\pi).
\]
Equality fields are the automorphic pullbacks of
$-2\log(2\pi)$.

\begin{proposition}\label{disk:prop:identify}
The gauge contraction has rate \eqref{disk:eq:diskrate}, with its stated
classical area and boundary measure graph. Moreover
$m_\delta=-4\log(2\pi)$ for every $\delta\in(0,1/2)$.
\end{proposition}
\begin{proof}
Every finite-rate preimage of a thirds-gauge field has cost
$B_{\D}(\psi)-m_\delta$ by Lemma~\ref{disk:lem:action}. There is no dependence
on the auxiliary mark in this action.

Conversely, let $\psi\in\mathcal G$. Choose the auxiliary second point
at boundary-length fraction $1/2$ from $\zeta_0$. Its measure has
positive density a.e., so this point is distinct from $\zeta_0$.
Uniformize to the strip with these endpoints. Finite Dirichlet energy
implies that the angular mean of the pulled-back field has the form
$-2|t|+O(1+\sqrt{|t|})$, so it tends to $-\infty$ at both ends and
attains a maximum. Translate such a maximum to zero. Subtract its
value to recover the raw admissible radial coordinate. The lateral
coordinate has zero angular mean and finite $H^1$ norm by the angular
Poincaré inequality. This is a finite-rate preimage with equal
auxiliary arc lengths, hence strictly inside every balance window
under consideration. It attains $B_{\D}(\psi)-m_\delta$.

The trace inequality bounds all constrained normalized strip actions
below by $-4\log(2\pi)$. The constant disk field, with an auxiliary
half-length point and the just constructed strip embedding, attains
that value. Thus $m_\delta=-4\log(2\pi)$.
Lemma~\ref{disk:lem:gauge}, the extended contraction principle, and
Lemma~\ref{disk:lem:forget} prove the asserted good LDP for the target
rooted field and its measures.

For the equality case in the thirds gauge, an equality automorphism
must take the three designated circle points to three equally spaced
points since each intervening image arc has Euclidean length $2\pi/3$.
It is therefore a rotation, by uniqueness of the automorphism taking
an ordered boundary triple to another. Its logarithmic derivative
vanishes. Hence the only zero field is the stated constant.
\end{proof}

\section{Original arc lengths and the scalar area law}\label{disk:sec:scalar}

Append an independent $U\sim\mathrm{Unif}(0,1)$. As a random variable
in $[0,1]$, its constant family has a good LDP at speed $\gamma^{-2}$
with rate zero on all of $[0,1]$. Independence and the product LDP,
followed by $u\mapsto(u,1-u)$, prove Theorem~\ref{disk:thm:main}.
All area and boundary graph constraints are preserved by conformal
covariance. Indeed, for the classical coordinate change the area
density acquires the factor $|F_\rho'|^2$ and the boundary density
acquires $|F_\rho'|$. The two strip ends were assigned zero mass.

\begin{corollary}[Explicit scalar contraction]\label{disk:cor:scalar}
The triple $(A_\gamma,L_{1,\gamma},L_{2,\gamma})$ has a good LDP with rate
\[
 K(a,\ell_1,\ell_2)=
 \begin{cases}
 4\log(4\pi a)-4+\dfrac1{\pi a},
       &a>0,\ \ell_i\ge0,\ \ell_1+\ell_2=1,\\
 +\infty,&\text{otherwise}.
 \end{cases}
\]
In particular, for each $a>0$,
\[
 \inf_{\substack{\psi\in\mathcal G\\\int_\D e^\psi=a}}I_{\D}(\psi)
       =4\log(4\pi a)-4+\frac1{\pi a}.
\]
\end{corollary}
\begin{proof}
The exact area law is
\[
 A_\gamma\sim\operatorname{InvGamma}(m_\gamma,b_\gamma),\qquad
 m_\gamma=4/\gamma^2,\qquad
 b_\gamma=\frac1{4\sin(\pi\gamma^2/4)}.
\]
These constants follow from \cite[Theorems 2.12 and 1.3]{ARS}.
The density on $(0,\infty)$ is
\[
 f_\gamma(a)=\frac{b_\gamma^{m_\gamma}}{\Gamma(m_\gamma)}
              a^{-m_\gamma-1}e^{-b_\gamma/a}.
\]
Since $b_\gamma/m_\gamma\to1/(4\pi)$ and
$\gamma^2m_\gamma=4$, Stirling's formula gives locally uniformly
for $a>0$,
\[
 \begin{aligned}
 -\gamma^2\log f_\gamma(a)
 &=4\left(\log\frac{m_\gamma a}{b_\gamma}-1\right)
      +\frac{\gamma^2 b_\gamma}{a}+o(1)\\
 &\longrightarrow4\log(4\pi a)-4+\frac1{\pi a}.
 \end{aligned}
\]
Integrating on a small interval about $a$ gives the lower bound
there, and taking a supremum of the density gives the upper bound
on compact subsets of $(0,\infty)$.
For upper tails use
$\E A_\gamma^q=b_\gamma^q\Gamma(m_\gamma-q)/\Gamma(m_\gamma)$
with $q=c/\gamma^2$, $0<c<4$. By Stirling,
$\limsup_{\gamma\downarrow0}\gamma^2\log\E A_\gamma^q=C_c<\infty$
since $q/m_\gamma=c/4<1$. Markov's inequality gives
\[
 \limsup_{\gamma\downarrow0}\gamma^2\log\PP(A_\gamma\ge L)
 \le C_c-c\log L\longrightarrow-\infty \quad(L\to\infty).
\]
For lower tails, $b_\gamma/A_\gamma$ is gamma with shape $m_\gamma$
and rate one. The bound
$\PP(b_\gamma/A_\gamma>b_\gamma/\epsilon)
 \le2^{m_\gamma}e^{-b_\gamma/(2\epsilon)}$
has logarithmic upper rate tending to $-\infty$ as $\epsilon\downarrow0$.
Thus the bounds on compact subintervals extend to all closed
and open sets in $[0,\infty)$. The rate diverges at zero and
at infinity, so its sublevels are compact.
Its product with $U$ gives the stated rate. Finally compare this LDP
with the contraction of Theorem~\ref{disk:thm:main}. Uniqueness of good
rates proves the variational identity.
\end{proof}

\begin{remark}[The area moment threshold]
For two independent disks, $\E (A_1+A_2)^m=\infty$ by the
inverse gamma law, and the same holds at order $m+1$. The unmarked
sphere welding uses the latter order. Part~\ref{part:welding}
shows how a restriction on the loop together with a cutoff on
sphere area keeps the two disk areas comparable.
Part~\ref{part:loop} implements the cutoff using three area marks.
\end{remark}

\clearpage

\part{Localized conformal welding stability}\label{part:welding}

\noindent
We prove Theorem~\ref{weld:thm:stability}. The difficulty in passing from disk convergence to welding is the
boundary correspondence. The traces of the two conformal maps vary
with the disks, as do the measures against which they are tested.
We will use uniform bounds in $H^{-\sigma}(\T)$, $0<\sigma<1/2$,
for the latter and compactness in $H^\sigma(\T)$ for the former.
Section~\ref{weld:sec:prob} proves that the norm bounds can be imposed
at arbitrarily small cost on the large deviation scale.

\section{Boundary compactness and passage to length coordinates}\label{weld:sec:trace}

\begin{lemma}[Quantiles]\label{weld:lem:quantiles}
Weak convergence of atomless full-support probability measures on
$\T$ to an atomless full-support measure implies uniform convergence
of the cumulative lifts on $[0,1]$ and of their inverse lifts.
\end{lemma}
\begin{proof}
Apply the partition argument of Lemma~\ref{disk:lem:gauge} on
$[0,1]$. Weak convergence at finitely many partition points and
monotonicity give $\|L_n-L\|_\infty\to0$. The inverse $q$ is
uniformly continuous. If $\omega_q$ denotes its modulus of
continuity, then
\[
 |q_n(u)-q(u)|=|q(L(q_n(u)))-q(u)|
 \le\omega_q(\|L_n-L\|_\infty).
\]
This includes the endpoints and proves the assertion.
\end{proof}

\begin{lemma}[Moving traces against moving measures]\label{weld:lem:trace}
Let $F_n$ be a bounded sequence in $H^1(\D;\R^d)$ converging locally
uniformly in the disk to $F$. This includes a uniformly bounded
sequence of univalent holomorphic maps converging locally uniformly.
Suppose $m_n\Rightarrow m$ are atomless full-support probability
measures on $\T$, with $m$ equivalent to arclength, and
$\sup_n\|m_n\|_{H^{-\sigma}}<\infty$ for $0<\sigma<1/2$.
Let $q_n,q$ be their quantiles. Then
\[
 \Tr F_n\to\Tr F\quad\hbox{strongly in }H^\sigma(\T),
 \qquad
 (\Tr F_n)\circ q_n\to(\Tr F)\circ q
                  \quad\hbox{in }L^1(\R/\mathbb Z).
\]
For a possibly singular $m_n$, evaluation of a Sobolev trace is
understood by continuous extension from smooth functions into
$L^1(m_n)$. This agrees with pointwise evaluation for continuous
traces.
\end{lemma}
\begin{proof}
For holomorphic univalent maps with $|F_n|\le M$, the $H^1$
bound follows from injectivity and the area formula, since
\[
 \int_\D|\nabla F_n|^2
 =2\operatorname{Area}(F_n(\D))\le2\pi M^2.
\]
In the general case, every weak $H^1$ limit must agree with the
locally uniform limit $F$. The compact trace map from $H^1(\D)$
to $H^\sigma(\T)$ proves the first assertion.
For a smooth vector function $v$ and a positive measure $m_n$,
\[
 \int_\T |v|\dd m_n
 \le \|m_n\|_{H^{-\sigma}}\||v|\|_{H^\sigma}
 \le C\|m_n\|_{H^{-\sigma}}\|v\|_{H^\sigma}.
\]
The last inequality follows from
$\big||v(x)|-|v(y)|\big|\le |v(x)-v(y)|$ in the fractional
seminorm. One can first regularize the norm at zero and pass to
the limit. This bound gives the stated extension by density.
For continuous traces, circular convolution converges uniformly
and in $H^\sigma$, so the two evaluations agree. With
$B_n=\Tr F_n$ and $B=\Tr F$ the estimate gives
\begin{equation}\label{weld:eq:dualerror}
 \int_\T|B_n-B|\dd m_n
 \le C\|m_n\|_{H^{-\sigma}}\|B_n-B\|_{H^\sigma}\longrightarrow0 .
\end{equation}
The weak limit $m$ satisfies the same dual norm bound, by testing
against smooth functions. Its evaluation agrees $m$-a.e. with
the arclength representative, since $m$ is equivalent to arclength.

It remains to handle $B\circ q_n$ without presupposing that $B$ is
continuous. Choose smooth $B^{(k)}\to B$ in $H^\sigma$. Quantile
substitution gives, for every nonnegative Borel function $H$,
\[
 \int_0^1 H(q_n(\ell))\dd\ell=\int_\T H\dd m_n.
\]
Consequently the errors obtained by replacing $B$ by $B^{(k)}$ in
$B\circ q_n$ and $B\circ q$ are at most
$C\sup_n\|m_n\|_{H^{-\sigma}}\|B-B^{(k)}\|_{H^\sigma}$.
For fixed $k$, uniform quantile convergence from
Lemma~\ref{weld:lem:quantiles} handles the smooth function $B^{(k)}$.
First let $n\to\infty$, then $k\to\infty$, and combine with
\eqref{weld:eq:dualerror}.
\end{proof}

\section{Excluding collapse}\label{weld:sec:collapse}

\begin{lemma}[Both maps collapse together, or neither does]
\label{weld:lem:collapse}
For any normal-family limits $f_1,g_2$ from
Theorem~\ref{weld:thm:stability}, either both are nonconstant univalent, or
both are nonzero constants $a,a^{-1}$ with $r\le |a|\le R$.
The latter alternative contradicts \eqref{weld:eq:caps}.
\end{lemma}
\begin{proof}
The normal-family alternatives are constant or univalent. Apply
Lemma~\ref{weld:lem:trace} to $f_{1,n}$ and $g_{2,n}$ separately.
The exact boundary relation is the bounded product identity
\[
 f_{1,n}(q_{1,n}(\ell))\,
 g_{2,n}(q_{2,n}(\theta_n-\ell))=1.
\]
The two factors converge in $L^1$ and are uniformly bounded.
Translation and reversal act continuously on $L^1(\R/\mathbb Z)$,
so we obtain the a.e. identity
\begin{equation}\label{weld:eq:traceproduct}
 (\Tr f_1)(q_1(\ell))\,
 (\Tr g_2)(q_2(\theta-\ell))=1 .
\end{equation}
Moreover the boundary annulus bounds pass by strong $L^2$ trace
convergence, giving
\[
 r\le|\Tr f_1|\le R,\qquad
 R^{-1}\le|\Tr g_2|\le r^{-1}\quad\hbox{a.e.}
\]
If $f_1$ is constant, \eqref{weld:eq:traceproduct} makes $\Tr g_2$ constant
$\nu_2$-a.e., hence arclength-a.e. since $\nu_2$ has positive density.
Uniqueness of a Hardy-space holomorphic function from its boundary
values makes $g_2$ constant. The converse is identical, and the
constants are as asserted.

Suppose this occurs. Then $f_{1,n}\to a$ and $f_{2,n}\to a$ locally
uniformly in spherical distance. The source area measures converge
weakly on $\overline\D$ to measures giving zero mass to $\T$.
An interior compact disk captures all but an arbitrarily small
source mass, uniformly for large $n$. On it the maps converge
uniformly. Testing \eqref{weld:eq:weldarea} against continuous spherical
functions therefore proves $\lambda_n\Rightarrow\delta_a$.
The closed caps lie strictly outside the seam annulus, so
$\delta_a(E_-)=\delta_a(E_+)=0$. Portmanteau contradicts
\eqref{weld:eq:caps}. Thus neither map is constant.
\end{proof}

\section{From almost-everywhere matching to a conformal sphere}\label{weld:sec:coverage}

We use the following two analytic facts.
\begin{enumerate}
\item A circle homeomorphism which is an isometric matching of
$e^{u_1}|dz|$ and $e^{u_2}|dz|$, with $u_i\in H^{1/2}(\T)$,
is a Weil--Petersson welding. Its canonical welding is a finite-energy
quasicircle and its conformal maps have continuous boundary extensions.
This follows from the isometric-welding theorem and the
Weil--Petersson characterization in
\cite[Theorems 2.6 and 3.7]{VW}. For the characterization of
Weil--Petersson homeomorphisms by absolute continuity and an
$H^{1/2}$ log derivative, see \cite[Theorem 1.1]{Shen}.
To apply the isometric-welding theorem with a
prescribed phase $\theta$, reparametrize the second source disk
by the rotation taking $1$ to $q_2(\theta)$ and pull back its
density by this rotation. Invert the second disk by $z\mapsto1/z$.
The correspondence now fixes $1$ and preserves orientation in
circle coordinates. The two log densities are still in
$H^{1/2}(\T)$, with finite-energy extensions, and both measures
have total mass one. This procedure accounts for a phase in length
coordinates even when length is nonuniform in angle.
\item A univalent holomorphic function on $\D$ belongs to $H^p$
for every $0<p<1/2$. A function in any $H^p$, $p>0$, with essentially
bounded boundary values is bounded by that boundary bound.
We use these standard Hardy-space facts from \cite[Chapter 3]{Duren}.
For meromorphic univalent maps, the area theorem after centering
the pole gives the corresponding statement after pole cancellation.
\end{enumerate}

\begin{lemma}[A bounded boundary trace gives a bounded collar]
\label{weld:lem:collar}
Let $g$ be bounded, holomorphic, and univalent on $\D$, and suppose
$|\Tr g|\ge c>0$ a.e. Put $F=1/g$. Then $F$ has at most one simple
pole in $\D$ and is bounded on some full collar
$\{t<|z|<1\}$. On that collar it has finite Dirichlet energy.
\end{lemma}
\begin{proof}
If $g$ has no zero, $F$ is holomorphic and univalent. The Hardy-space
facts above and $|\Tr F|\le c^{-1}$ make $F$ bounded on all of $\D$.
If $g$ has a zero $a$, it is simple. Precompose with a disk
automorphism taking $0$ to $a$. The resulting meromorphic univalent
function has Laurent expansion
\[
 \widetilde F(z)=a_{-1}/z+a_0+\sum_{k\ge1}a_kz^k .
\]
The exterior area theorem gives
$\sum_{k\ge1}k|a_k|^2\le |a_{-1}|^2$.
Thus $z\widetilde F\in H^2$ and its boundary modulus is at most
$c^{-1}$. It is therefore bounded by $c^{-1}$ in the disk.
After undoing the automorphism, $F$ is bounded on a collar avoiding
$a$. Univalence and the area formula bound its Dirichlet energy on
that collar by twice the area of a bounded image.
\end{proof}

\begin{lemma}[Coverage from trace matching]\label{weld:lem:coverage}
Let $f_1,g_2$ be the nonconstant limits above, and $f_2=1/g_2$.
Then their a.e. boundary matching identifies them with a common
Möbius transform of the canonical finite-energy welding of
$\nu_1,\nu_2$ with phase $\theta$. In particular they cover the
sphere apart from their common Jordan seam.
\end{lemma}
\begin{proof}
Let $X$ be the compact surface obtained by joining the two closed
disks by the limiting length correspondence
\[
 q_1(\ell)\sim q_2(\theta-\ell).
\]
The classical isometric-welding input equips $X$ with a Riemann
sphere structure. The seam is a finite-energy quasicircle in a
uniformization of $X$. This construction depends only on the limiting
measures and phase, not on the approximate geometries.

Define $F=f_i$ on the open disk $i$. The boundary traces match a.e.
by \eqref{weld:eq:traceproduct}. We must justify holomorphic gluing before
claiming a continuous global map. The first branch $f_1$ is bounded
with finite Dirichlet energy. By Lemma~\ref{weld:lem:collar}, the second
branch is also bounded with finite Dirichlet energy on a full source
collar and has at most one simple interior pole. Equality of length
traces is equality of arclength-a.e. source traces, because the
limiting measures have positive densities. The trace functions belong
to $H^{1/2}$.

Here are the trace details in the canonical welding chart. Denote
its two disk maps by $h_i$ and choose the canonical seam to be
bounded. Its finite energy makes it chord-arc
\cite[Theorem 1.1]{Bishop}. Each $h_i$ sends
source arclength to a measure equivalent to arclength on that
seam, by mutual absolute continuity of harmonic measure and
arclength for a chord-arc domain \cite{JK}. We may cut off $f_2$ on a compact
subset of the source to remove its possible pole, leaving it
unchanged on a full collar. For either branch, compose the resulting
function with $h_i^{-1}$. Conformal invariance preserves its
Dirichlet integral. By \cite[Lemma A.6]{VW}, the trace of this
composition pulled back by $h_i$ is exactly the original disk
trace. In the exterior chart one first inverts about a point in
the other component. The measures $(h_i)_*\nu_i$ coincide by the
definition of the canonical welding and are equivalent to seam
arclength. Hence \eqref{weld:eq:traceproduct} and the lower bound
on $|\Tr g_2|$ imply that the two transported traces agree
arclength-a.e. on the canonical seam.

Apply \cite[Lemma A.4]{VW} to the real and imaginary parts.
It gives a $W^{1,2}_{\loc}$ function across the seam, equal on a
neighborhood of it to the original branches on the two sides.
Since the seam has planar area zero, its weak $\bar\partial$
derivative vanishes there and on both open sides in that
neighborhood. Weyl's lemma makes the glued function holomorphic
across the seam. We can now restore the original second branch
off the collar, with its possible simple pole.

Hence $F$ is a nonconstant meromorphic function on the compact
Riemann sphere $X$, with at most one pole, necessarily simple.
A nonconstant meromorphic function on a compact sphere must have a
pole. Its degree is therefore one. Thus $g_2$ has one interior zero
and $F:X\to\CS$ is a conformal bijection. It is a Möbius map after
uniformizing $X$.

This proves full coverage, continuity and boundary injectivity of
the limiting branches, and the finite-energy Jordan nature of the
seam. No removability of a possibly non-Jordan Hausdorff limit was
assumed.
\end{proof}

\section{Hausdorff convergence, measures, and normalization}\label{weld:sec:convergence}

\begin{proof}[Completion of Theorem~\ref{weld:thm:stability}]
Normal families give the first extraction. Lemmas~\ref{weld:lem:collapse}
and \ref{weld:lem:coverage} identify its maps and seam. Their continuous
boundary values lie in the closed annulus since the a.e. bounds
extend by continuity. The second image
contains $\infty$, so it is the unbounded component and the first
image is the bounded component. The inherited bound $|g_2|\le1/r$
excludes $0$ from the second image. The seam also avoids $0$,
which therefore lies in the first image.

Let $K$ be any Hausdorff subsequential limit of $\eta_n$.
A compact subset of $f_i(\D)$ is contained in $f_{i,n}(\D)$ for all
large $n$, by local inverse convergence (use $g_{2,n}$ near
$\infty$). Its small neighborhood is therefore disjoint from
$\eta_n$. Thus $K$ is contained in $\eta$. Conversely, for a point
of $\eta$, choose arbitrarily nearby points in its two complementary
components and join them in an arbitrarily small ball. For large $n$
the two chosen points belong to the corresponding different
components of $\CS\setminus\eta_n$, so that joining path meets
$\eta_n$. Hence every point of $\eta$ belongs to $K$. This proves
Hausdorff convergence.

For area measures, fix a continuous spherical test $H$.
Choose source interior compact sets leaving arbitrarily small
$\mu_i$-mass in their complements, using concentric closed
subdisks whose boundary circles have $\mu_i$-mass zero.
Weak convergence on the closed disk gives the same bound
asymptotically for $\mu_{i,n}$. On those compact sets
$H\circ f_{i,n}\to H\circ f_i$ uniformly. A cutoff and weak convergence
of the source measures now give the asserted area convergence.
This uses crucially that the limiting source area measures have
zero boundary mass.

For the seam measure use Lemma~\ref{weld:lem:trace} on $f_{1,n}$.
After coverage the limiting boundary function is continuous.
Consequently \eqref{weld:eq:dualerror}, boundedness on the annulus, and
weak convergence of $\nu_{1,n}$ imply
$(f_{1,n})_*\nu_{1,n}\Rightarrow(f_1)_*\nu_1$.
The identical measure is obtained from side two by exact matching.
Multiplication by $S_n^{-1/2}\to S^{-1/2}$ gives the normalization
in the statement.

Finally, coverage and local inverse convergence put the three
retained inverse coordinates at
$f_1^{-1}(b_1),f_1^{-1}(b_2),f_2^{-1}(b_3)$ in the open disks.
The first two are distinct. Any two subsequential candidates for the
same disk data, phase, and limiting inverse coordinates differ by
a Möbius map, by Lemma~\ref{weld:lem:coverage}. That map fixes the three
distinct $b_j$, so is the identity. Every subsequential limit is
therefore the same, giving the full-sequence assertion.
\end{proof}

\begin{corollary}[A conditional uniform version]\label{weld:cor:uniform}
On a sequentially compact family of input data and inverse-coordinate
normalizations satisfying the hypotheses above, with every limit on
the finite-rate graph, a common bound \eqref{weld:eq:sobbound}, and the
fixed annulus and cap localization, the output maps and curves depend
continuously and uniformly on those data.
\end{corollary}
\begin{proof}
If uniform continuity failed, two sequences whose input distances
tend to zero would have output distance bounded below. Extract a
common limiting input. The theorem and uniqueness of its normalized
welding contradict that lower bound.
\end{proof}

\section{The coordinate formula and the ambient field}\label{weld:sec:ambient}

Let $g_0$ be a fixed smooth round metric of area one on the sphere.
In a complex chart $w$ write $g_0=e^{\rho(w)}|dw|^2$ and define the
intrinsic conformal Jacobian
\[
 J_{g_0}f(z)=e^{\rho(f(z))}|f'(z)|^2 .
\]
This is smooth and positive on the source of a conformal immersion,
also at a pole when evaluated in the other spherical chart.

For $\gamma_n\downarrow0$ put
$c_n=\gamma_nQ_{\gamma_n}=2+\gamma_n^2/2$.
If $H_n=\gamma_n h_n$ is the flat-chart scaled ambient field, its
scalar version is
$U_n=H_n-\tfrac{c_n}{2}\rho$.
After shifting the disks to make total sphere area one, the exact
coordinate rule reads
\begin{equation}\label{weld:eq:exactcoord}
 \psi_{i,n}-\log S_n
 =U_n\circ f_{i,n}
       +\frac{c_n}{2}\log J_{g_0}f_{i,n}
 \quad\hbox{in }\mathcal D'(\D_i).
\end{equation}

\begin{proposition}[Closedness of the coordinate formula]
\label{weld:prop:coord}
Assume the hypotheses of Theorem~\ref{weld:thm:stability} and
\eqref{weld:eq:exactcoord}. If $U_n\to U$ in distributions on
the sphere, then for every subsequential pair of limiting maps,
\begin{equation}\label{weld:eq:classcoord}
 \psi_i-\log S=U\circ f_i+\log J_{g_0}f_i
 \quad\hbox{in }\mathcal D'(\D_i).
\end{equation}
If $U\in H^1(\CS,g_0)$, it is uniquely determined by the disk data
and limiting maps, as an a.e. function. Without such a global
regularity restriction the off-seam formulas do not determine a
distribution supported on the seam.
\end{proposition}
\begin{proof}
For a source test $\zeta\in C_c^\infty(\D_i)$, write its pushforward
density in a target chart as
\[
 T_{i,n}\zeta(w)
 =\zeta(f_{i,n}^{-1}(w))\,|(f_{i,n}^{-1})'(w)|^2,
\]
extended by zero outside the image. In a target volume convention
$dA_{g_0}$, multiply the displayed density by $e^{-\rho(w)}$. The supports lie in a common interior compact
subset of the limiting component. Convergence of the univalent maps
and their local inverses gives
$T_{i,n}\zeta\to T_i\zeta$ in $C_c^\infty$.
A partition into spherical charts handles a source compact crossing
the pole. Distributional convergence of $U_n$ gives
\[
 \langle U_n,T_{i,n}\zeta\rangle\to
 \langle U,T_i\zeta\rangle.
\]
Also $\frac{c_n}{2}\log J_{g_0}f_{i,n}\to
\log J_{g_0}f_i$ smoothly on source compact sets, and $S_n\to S$.
Passing to the limit in \eqref{weld:eq:exactcoord} proves
\eqref{weld:eq:classcoord}. Coverage leaves only the zero-area seam.
Thus two $H^1$ candidates agreeing off it agree a.e.
\end{proof}

\begin{proposition}[The classical ambient field exists]
\label{weld:prop:ambient}
The limiting disk fields and maps define a unique
$U_*\in H^1(\CS,g_0)$ by
\[
 U_*\circ f_i=\psi_i-\log S-\log J_{g_0}f_i.
\]
It satisfies
\[
 e^{U_*}dA_{g_0}=\lambda,\qquad
 \int_{\CS}e^{U_*}dA_{g_0}=1,
\]
and its common seam length is $S^{-1/2}$.
\end{proposition}
\begin{proof}
For the bounded branch, $\log|f_1'|$ has finite Dirichlet
integral by \cite[Theorem 2.6]{VW}. The same is true of
$\log|g_2'|$ for $g_2=1/f_2$, whose image is bounded since
the first component contains $0$. Use the smooth spherical metric
in the reciprocal coordinate on this second image. The metric
density is smooth with bounded derivatives on the corresponding
compact sets in both charts, and the two bounded univalent maps
have finite Dirichlet integrals. Thus $\log J_{g_0}f_i\in H^1(\D)$,
including at the pole of $f_2$. Conformal invariance gives finite
Dirichlet integral on each target component for the functions
specified by the two pullbacks.

The finite-energy seam is chord-arc. Its conformal boundary maps are
absolutely continuous, with nonzero derivatives a.e. Equality of the
pushforward boundary length measures means that
\[
 e^{\Tr\psi_1/2}/|f_1'|
   =e^{\Tr\psi_2/2}/|f_2'|
\]
after identifying target arclength coordinates. Taking logarithms and
subtracting the common $\log S$ and background metric term gives
equality of the two traces of $U_*$. More precisely, apply the
conformal trace identity and the gluing lemma
\cite[Lemmas A.6 and A.4]{VW} in a neighborhood of the seam as in
Lemma~\ref{weld:lem:coverage}. The local functions have fixed
additive constants, so the result lies in $H^1$ on the compact
sphere. Uniqueness follows since the seam has area zero.
Changing variables separately gives
\[
 (f_i)^*(e^{U_*}dA_{g_0})=S^{-1}e^{\psi_i}\dd^2z,\qquad
 (f_i|_\T)^*(e^{\Tr U_*/2}ds_{g_0})
       =S^{-1/2}e^{\Tr\psi_i/2}|dz|.
\]
Here $ds_{g_0}$ denotes spherical arclength along the seam. These
formulas give the asserted area measure, mass and length.
\end{proof}

\begin{remark}[Why global ambient convergence is a separate issue]
\label{weld:rem:seamdefect}
The geometry theorem does not assert $U_n\to U_*$ globally in a
negative Sobolev topology. Even smooth classical fields show the
obstruction. Keep the seam equal to the unit circle and take a smooth
nonnegative bump $\chi$ supported in $(1,2)$. In an annular coordinate
put
\[
 V_n(w)=-n\chi(n(|w|-1)).
\]
It vanishes near the seam itself and outside a collar of width
$O(1/n)$. Its traces on the seam vanish, and its pullbacks to both
open disks tend to zero locally smoothly. Its exponential area
measures tend weakly to those of the unperturbed smooth field,
and boundary length measures are unchanged. But $V_n$ tends
distributionally to a nonzero negative multiple of arclength
measure on the seam. Adding a scalar normalization tending to zero
does not remove this defect.

In particular, global tightness alone would not identify the
limit. One would have to exclude distributions supported on the
seam, for example by showing that every ambient limit has finite
Dirichlet energy. The loop projection only requires the classical
field of Proposition~\ref{weld:prop:ambient}.
\end{remark}

\section{Why the Sobolev localization is available}\label{weld:sec:prob}

\begin{lemma}[Hilbert-valued GMC bound]\label{weld:lem:gmc}
Let $X$ be a centered boundary Gaussian field with covariance
$-2\log|t-u|+O(1)$ in a smooth compact boundary chart, and let
$M_a=\zeta:e^{aX/2}:\,dt$ with a fixed smooth nonnegative cutoff
supported inside the chart.
For $0<\sigma<1/2$ and $0<\beta<2\sqrt{\sigma}$,
\[
 \E\|M_\beta\|_{H^{-\sigma}}^2<\infty,\qquad
 \left\|\|M_\gamma\|_{H^{-\sigma}}\right\|_
 {L^{1+\beta^2/\gamma^2}}\le C_{\beta,\zeta},
 \quad 0<\gamma\le\beta .
\]
For conditional expectations $P_N$ onto increasing finite families
of smooth Gaussian coordinates whose union generates the Gaussian
sigma-field of $X$,
\[
 \left\|\|M_\gamma-P_NM_\gamma\|_{H^{-\sigma}}\right\|_
 {L^{1+\beta^2/\gamma^2}}\le\epsilon_N,\qquad \epsilon_N\to0.
\]
\end{lemma}
\begin{proof}
The positive Bessel kernel of $(1-\Delta)^{-\sigma}$ behaves as
$|t-u|^{2\sigma-1}$ near zero. Wick's identity gives the integrable
second-moment majorant
\[
 C|t-u|^{2\sigma-1-\beta^2/2},
\]
since $\beta^2<4\sigma$. To justify convergence, mollify the field in the chart at
two radii. The mixed covariance is bounded above by
$2\log^+(1/|t-u|)+C$ uniformly in the radii. This follows by
rescaling the logarithm when $|t-u|$ is at most twice the larger
support radius and by direct comparison otherwise. At Lebesgue
points off the diagonal it converges to the original covariance.
Apply the displayed integrable bound to both second moments and
their mixed inner product. The expected squared norm of the
difference tends to zero. This proves convergence in
$L^2(H^{-\sigma})$.

Let $T_\rho$ be the Gaussian Mehler operator, averaging the independent
noise in $\rho X+\sqrt{1-\rho^2}X'$. Gaussian integration, first at a
regularization, gives $T_\rho M_\beta=M_{\rho\beta}$.
Jensen for the Hilbert norm and scalar hypercontractivity give
\[
 \|\|T_\rho F\|_H\|_{L^q}
 \le\|\|F\|_H\|_{L^2},\qquad q-1\le\rho^{-2}.
\]
Take $\rho=\gamma/\beta$. The finite coordinate families are
linear Gaussian coordinates in the Gaussian space of $X$.
Orthogonally decompose this space into their span and its
independent complement. Integrating out the latter commutes with
the Mehler averaging, first on cylinder functions and then by
$L^2$ density. Thus $P_N T_\rho=T_\rho P_N$, and we may apply
the same estimate to
$M_\beta-P_NM_\beta$. Hilbert-valued $L^2$ martingale convergence
makes its norm tend to zero. This is the argument of
\cite[Lemma 3.2]{wedges}.
\end{proof}

\begin{proposition}[Boundary norm localization for the disk]
\label{weld:prop:normtight}
The unit-total-boundary disk law in the quantum-thirds gauge admits
the exponential localization
\[
 \lim_{M\to\infty}\limsup_{\gamma\downarrow0}
 \gamma^2\log\PP\{\|\nu_\gamma\|_{H^{-\sigma}(\T)}>M\}
 =-\infty,\qquad 0<\sigma<\tfrac12 ,
\]
using the raw strip representation and balanced-mark moment estimate
of Part~\ref{part:disk}.
\end{proposition}
\begin{proof}
We bound the raw norm first and then localize the division by
perimeter and the change of coordinates separately.
Work first in the raw strip compactified by a fixed conformal map
$\chi:\R\times(0,\pi)\to\D$. Localize the weighted Brownian norm by
$\|\gamma B\|_*\le K$. The radial envelope of Part~\ref{part:disk} gives,
on the strip cell $[j,j+1]$ and either horizontal boundary,
\[
 e^{\gamma R_\gamma/2}
 \le \min\{1,\exp(-|j|/2+C_K(1+|j|)^{3/4})\}
\]
after harmless changes to constants.

A cell at distance $|j|$ from the center is mapped to a circular arc
of size comparable to $e^{-|j|}$. Rescaling a measure in
$H^{-\sigma}$ costs at most
$C e^{(1/2-\sigma)|j|}$. Indeed the chord distance of two points
in the cell after applying $\chi$ is comparable to
$e^{-|j|}|t-u|$, by integration of $\operatorname{sech}t$ on
the boundary. The kernel in the squared norm is thus bounded
by $C e^{(1-2\sigma)|j|}|t-u|^{2\sigma-1}$. Use a translated
smooth cutoff equal to one on the cell to apply
Lemma~\ref{weld:lem:gmc}.
Positivity of that kernel allows the radial density to be bounded
by its cell supremum, without a Hölder multiplier assumption.
Minkowski and Lemma~\ref{weld:lem:gmc}, uniformly in the cell index, give
a conditional $L^{1+\beta^2/\gamma^2}$ bound for the norm of the full
pushed raw measure by a constant $C_K$. The summability needed is
\[
 \sum_{j\in\mathbb Z}
 \exp(-\sigma|j|+C_K(1+|j|)^{3/4})<\infty .
\]
Thus
\[
 \PP\{\|\chi_*\nu_\gamma^{\rm raw}\|_{H^{-\sigma}}>M\}
 \le\PP\{\|\gamma B\|_*>K\}
       +(C_K/M)^{1+\beta^2/\gamma^2}.
\]
Fernique bounds the first term by $C e^{-cK^2/\gamma^2}$.
First let $M\to\infty$, then $K\to\infty$.

Apply Corollary~\ref{disk:cor:tilted-spatial} to the preceding
tail bound. In detail, if its upper logarithmic rate at threshold
$M$ is $-L_M$ with $L_M\to\infty$, the upper rate under
$Q_{\gamma,\delta}$ is at most
$C_{b,\delta}/b-4\log(2\pi)-(1-1/b)L_M$.
Restrict $T\ge t_0>0$ before dividing the raw measure by $T$.
The norm then grows by at most a factor $t_0^{-1}$.
The probability of the omitted part is bounded by
$t_0^{4/\gamma^2-1}$ divided by that normalizer, so is removable
as $t_0\downarrow0$.

Finally the thirds-gauge change is a disk automorphism determined
by three boundary quantiles. On any set where these quantiles have
pairwise separation at least $d>0$, its boundary pushforward has a
uniformly bounded operator norm on $H^{-\sigma}$ by duality,
since the automorphisms and their inverses have uniformly bounded
derivatives on the circle. Given a finite level $L$, the normalized
strip LDP and Lemma~\ref{disk:lem:gauge} give an open neighborhood
of the entire $L$-sublevel on which the three quantiles stay
separated by some $d_L>0$. The closed complement has upper
logarithmic rate at most $-L$. We may therefore first send the
norm threshold to infinity on this neighborhood, then let
$L\to\infty$.
After reembedding and forgetting the balanced auxiliary mark the
law is exactly the desired rooted unit-boundary law. Combining
these localizations proves the proposition.
\end{proof}

On the event \eqref{weld:eq:caps}, each component contains its
corresponding cap. Since the seam is disjoint from the caps,
\[
 \varepsilon\le \frac{a_{1,n}}{S_n}\le1-\varepsilon .
\]
In Part~\ref{part:loop} this observation allows us to use the
preceding norm estimate even after weighting the two disk laws
by a power of their total area.

\clearpage

\part{The restricted SLE loop LDP}\label{part:loop}

\noindent
We prove Theorem~\ref{loop:thm:main}. We first identify the law of
the loop under the weighted measure \eqref{loop:eq:Zmeasure}. We
then derive large deviation bounds for this measure and determine
the cost of normalization.

\section{The loop marginal in the three-point embedding}
\label{loop:sec:gauge}

\paragraph{Measurability of the restriction.}
The SLE loop measure is Borel on the space of Jordan curves with
the Hausdorff metric \cite[Proposition B.2]{BJ}.
The set $\mathcal K_{r,R}$ is Borel. Indeed, in
$C(\overline\D;\C)$ consider injective maps holomorphic in $\D$
with $f(0)=0$, $f'(0)>0$ and boundary values in the closed
annulus. These are Borel conditions. For injectivity, require
a positive minimum image separation on each compact set
$|z-w|\ge1/n$. The continuous map $f\mapsto f(\T)$ is injective
on this family by uniqueness of the normalized Riemann map.
Its image equals $\mathcal K_{r,R}$ by the Jordan extension
theorem, so the Lusin--Souslin theorem applies.

\paragraph{The area cutoff and the marks.}
Consider the disks, gluing phase and three area marks in
Section~\ref{loop:sec:statement}, with targets \eqref{loop:eq:targets}.
The two inequalities on the caps imply
$\varepsilon\le A_1/S\le1-\varepsilon$ on the loop restriction.
In particular Lemma~\ref{loop:lem:balanced} below bounds $Z_\gamma$
by a finite integral.

On $\{\eta_\gamma\in\mathcal K_{r,R}\}$, the first two marks lie in
the bounded component and the third in the unbounded component.
Consequently the only component labels of the marks are $(1,1,2)$
and $(2,2,1)$. Swapping the source disks preserves the phase
relation and exchanges these two events. We keep both patterns in
the integral and use the first for the stability arguments.

\begin{lemma}[Exact loop marginal]\label{loop:lem:factor}
There are a finite positive constant $d_\gamma$ and a finite
field-only area-measure law $\Sigma_\gamma$ such that
\begin{equation}\label{loop:eq:factor}
 Z_\gamma(B)=d_\gamma
 \Sigma_\gamma(C_\varepsilon)\,
 \mathfrak m_{\gamma^2}(B\cap\mathcal K_{r,R}).
\end{equation}
Whenever $0<Z_\gamma<\infty$, both restricted factors are positive
and finite and $Z_\gamma(B)/Z_\gamma=P_{\gamma^2}^{r,R}(B)$.
\end{lemma}
\begin{proof}
Write $\mathrm{QS}_\gamma$ for the unmarked sphere measure
and $\mathrm{QD}_\gamma(\ell)$ for the unmarked disk measure at
perimeter $\ell$. The exact input is \cite[Theorem 1.1 and
Section 2.4]{AHS}. For a constant $c_{\rm w}(\gamma)\in(0,\infty)$
it gives the identity of decorated quantum surfaces
\begin{equation}\label{loop:eq:AHS}
 \mathrm{QS}_\gamma\otimes\mathfrak m_{\gamma^2}
 =c_{\rm w}(\gamma)\int_0^\infty \ell\,
    \mathrm{Weld}\bigl(\mathrm{QD}_\gamma(\ell),
                      \mathrm{QD}_\gamma(\ell)\bigr)\dd\ell .
\end{equation}
The matching parameter in this integral is uniform in length.
Measuring it as a fraction of $\ell$ gives the independent phase
in \eqref{weld:eq:matching}. Forgetting orientation on both sides
leaves the identity valid for traces.

\emph{Area of the seam.}
First choose a representative of the sphere as a function of the
sphere alone. In these coordinates almost every loop has spherical
area zero, since its dimension is $1+\kappa/8<2$ by Beffara's
dimension theorem \cite{Beffara} and the loop representation
in \cite[Section 2.5]{AHS}. To check quantum area as well, let $\mu$
be any fixed finite measure on the sphere. For a fixed loop of zero
spherical area and a Haar-uniform spherical rotation $D$, Tonelli
gives
\[
 \int \mu(D\eta)\dd D
 =\int_{\CS}\PP_D\{D^{-1}w\in\eta\}\,\mu(dw)=0.
\]
Integrate this identity against $\mathfrak m_{\gamma^2}$ and use
rotation invariance. It follows that $\mu(\eta)=0$ for almost every
loop under this measure. Apply this with the sphere area measure
for each fixed sphere. The property is intrinsic and hence holds
on the welding side of \eqref{loop:eq:AHS} as well. In particular
the sphere area is the sum of the two component areas.

\emph{A finite interval of sphere areas.}
Restrict both sides of \eqref{loop:eq:AHS} to surfaces of area
$a\in[1,2]$. For a sphere field $\phi$ let
$\bar\mu_\phi=\mu_\phi/a$. Sample three points using the
probability kernel $K_\phi=\bar\mu_\phi^{\otimes3}$. Shift the
field by $-\gamma^{-1}\log a$, and let $M_x$ send the points
to \eqref{loop:eq:targets}. The normalized measure and loop in the
new coordinates are independent of the initial choice of
representative, since a change of representative by $D$ replaces
$M_x$ by $M_x\circ D^{-1}$ for the transformed marks.
For the equivalence of the constructions of the unit-area sphere
in \cite{DKRV,DMS} with three area-typical marks, see
\cite[Theorem 1.1]{ArHS}.

Write $\Sigma_\gamma$ for the pushforward of
$\one_{\{1\le a\le2\}}\mathrm{QS}_\gamma(d\phi)K_\phi(dx)$
by $(\phi,x)\mapsto(M_x)_*\bar\mu_\phi$. This is a finite nonzero
measure. Indeed, the unmarked sphere is the weight-$4-\gamma^2$
two-pointed sphere reweighted by $a^{-2}$ with its marks forgotten.
The weight is less than $4$, so the mass on $[1,2]$ is finite
by \cite[Definition 2.6 and Remark 2.7]{AHS}, and positivity
follows from the zero mode. For nonnegative tests $F,G$, Möbius
invariance and Tonelli give
\[
 \begin{aligned}
 &\int_{1\le a\le2}\mathrm{QS}_\gamma(d\phi)K_\phi(dx)
        F((M_x)_*\bar\mu_\phi)
        \int G(M_x\eta)\,\mathfrak m_{\gamma^2}(d\eta)\\
 &\hspace{3em}=\Sigma_\gamma(F)\,\mathfrak m_{\gamma^2}(G).
 \end{aligned}
\]
This step uses the product representation of the left side of
\eqref{loop:eq:AHS}. It requires no conditional probability on an
infinite loop space.

\emph{The same transformation on the disk side.}
Forgetting the two marks in the perimeter disintegration of
Proposition~\ref{disk:prop:reflection} divides its mass by $\ell^2$.
Thus $|\mathrm{QD}_\gamma(\ell)|=N_\gamma\ell^{-m-2}$, in agreement
with \cite[Definition 2.3 and Lemma 2.4]{AHS}.
Its probability law is a unit-boundary disk shifted by
$(2/\gamma)\log\ell$. This multiplies its area measure by
$\ell^2$ and leaves the fractional length matching unchanged.
For fixed unit-disk data, $a=\ell^2S$, and the total shift after
normalizing the sphere is
$(2/\gamma)\log\ell-\gamma^{-1}\log a=-\gamma^{-1}\log S$.
For each fixed pair of unit disks of positive finite areas,
the condition $1\le\ell^2 S\le2$ selects an interval of positive
length. Scaling both fields by a common additive constant preserves
the welding correspondence. Thus the almost sure welding statement
under the length integral also applies to the probability inputs
here, by Fubini. The length integral contributes
\[
 \ell^{-2m-3}\dd\ell
    =\tfrac12a^{-m-2} S^{m+1}\dd a,\qquad
 d_\gamma^{-1}
    =\frac{c_{\rm w}(\gamma)N_\gamma^2}{2}
      \int_1^2 a^{-m-2}\dd a .
\]
In particular the area interval contributes a finite positive
constant independent of the disk data. After pulling the three
marks back to the source, their joint law is
$((\mu_1\oplus\mu_2)/S)^{\otimes3}$. In the first label pattern
the marked factor is explicitly
\[
 S^{m+1}\prod_{j=1}^3\pi_\gamma(dx_j)
       =S^{m-2}\mu_1(dx_1)\mu_1(dx_2)\mu_2(dx_3).
\]
The factor $S^{-3}$ is part of the sampling probability.
The three marks are sent to fixed points after sampling, so no
density of their positions at those points enters the formula.

Consequently the disk expression for the same pair of tests is
$d_\gamma^{-1}\E[S^{m+1}F(\lambda_\gamma)G(\eta_\gamma)]$.
Taking $F=C_\varepsilon$ and
$G=\one_{B\cap\mathcal K_{r,R}}$ proves \eqref{loop:eq:factor}.
The interval calculation also shows that any other compact
interval of positive length inside $(0,\infty)$ yields the same
identity after adjusting the scalar. If $0<Z_\gamma<\infty$,
both restricted factors must be positive and finite by Tonelli.
Dividing the formula by its value at $B=\mathcal H$ proves the
claim.
\end{proof}

\begin{lemma}[Sampling marks has zero rate]\label{loop:lem:marks}
The disk data, phase, and three labelled source points have a good
joint LDP with rate
\[
 \mathcal I_0=I_\D(\psi_1)+I_\D(\psi_2)
\]
on the classical disk graphs, for every phase and every triple in
the compact space $\mathcal A^3$, and infinity otherwise.
\end{lemma}
\begin{proof}
The two disks are independent. The uniform phase has zero rate
on its compact circle, so the product LDP gives the asserted rate
for the disks and phase. At every finite-rate disk datum, $S>0$
and $\pi=(\mu_1\oplus\mu_2)/S$ has full support on $\mathcal A$.
In particular every nonempty open set $O$ of mark triples satisfies
$\pi^{\otimes3}(O)>0$, even when it is a neighborhood of a triple
with coincident or boundary points. The sampling law depends weakly
continuously on the measures at this datum. By Portmanteau the
conditional probability of $O$ is at least
$\pi^{\otimes3}(O)/2$ throughout a sufficiently small neighborhood.
Applying the marginal lower bound to a product neighborhood inside
the given open set proves the joint lower bound.

For a closed set of inputs with marks, projection along
$\mathcal A^3$ is closed because $\mathcal A^3$ is compact.
The joint probability is at most that of its projection, and
the infima of the stated rates on the two sets agree. This gives
the upper bound. Finally the joint sublevels are products of the
compact marginal sublevels with $\mathcal A^3$.
\end{proof}

\section{Anchored stability needed for the lower bound}
\label{loop:sec:anchored}

Theorem~\ref{weld:thm:stability} gives closedness on the annulus/cap
restriction. For a lower bound we also need stability \emph{before}
assuming that the approximate outputs satisfy that restriction.
Interior area anchors supply it.

\begin{lemma}[Stability with three interior anchors]
\label{loop:lem:anchored}
Suppose the disk enhanced data converge to finite-rate data, phases
converge, and boundary $H^{-\sigma}$ norms are uniformly bounded
for some $0<\sigma<1/2$. Suppose in addition the area-mark pattern
is $(1,1,2)$ and the three source points converge to interior points,
with the first two distinct. Embed every actual welding by
\eqref{loop:eq:targets}. Then the maps, Hausdorff loop, and area
measure converge to the unique classical welding in that
normalization. No annulus or cap assumption on the approximate
outputs is required.
\end{lemma}
\begin{proof}
Write $f_{1,n}$ for the first branch and $g_{2,n}=1/f_{2,n}$ for the
reciprocal of the second. The first branch is holomorphic because
$\infty$ belongs to the other component. Write $z_{j,n}$ for the
disk coordinate of the $j$th mark. Precompose the first map with
\[
 a_n(z)=\frac{z+z_{1,n}}{1+\overline{z_{1,n}}z},\qquad
 F_n=f_{1,n}\circ a_n,\qquad w_n=a_n^{-1}(z_{2,n}).
\]
Then $a_n(0)=z_{1,n}$, so $F_n(0)=0$ and $F_n(w_n)=b_2$.
The distinct interior limits imply
$0<c\le|w_n|\le d<1$ for all large $n$. Koebe's growth bounds give
\[
 \frac{|w_n|}{(1+|w_n|)^2}|F_n'(0)|
 \le |b_2|\le
 \frac{|w_n|}{(1-|w_n|)^2}|F_n'(0)|.
\]
As $b_2=r/4\ne0$, the derivatives are bounded above and away
from zero. The same growth bounds on compact subdisks imply local
normality. Every limit is nonconstant and univalent. The Koebe
quarter theorem gives a common disk about $0$ in all the images.
Since the $a_n$ converge to a disk automorphism and the inverses
converge locally uniformly, these conclusions also hold for the
original $f_{1,n}$.

Disjointness now bounds $g_{2,n}$ uniformly on the whole disk.
Its limits are univalent or constant, and the third interior
anchor gives $g_{2,n}(z_{3,n})=0$. A constant limit must therefore
be zero. We rule this out without assuming a global Euclidean
bound on $f_{1,n}$.

Let $\iota:\CS\to\mathbb S^2\subset\R^3$ be stereographic
identification. The maps $\iota\circ f_{i,n}$ have uniformly
bounded $H^1$ norms since their Dirichlet energies are twice the
spherical areas of their injective images, hence at most $8\pi$.
Interior convergence identifies their weak limits.
Lemma~\ref{weld:lem:trace} for $d=3$ applies to these maps.
The two traces in length coordinates agree after reversal and
translation by $\theta_n$. These operations pass to the limit in
$L^1$ as in Lemma~\ref{weld:lem:collapse}. In particular the
limiting spherical traces agree a.e. in length coordinates.

If $g_{2,n}\to0$, its spherical trace limit is the point $\infty$.
Matching would make the spherical boundary trace of $f_1$ equal
to $\infty$ a.e. for $\nu_1$, hence arclength-a.e.
But the holomorphic univalent map $f_1$ belongs to $H^p$ for
$0<p<1/2$ and has finite radial boundary values a.e. The radial
restrictions of $\iota\circ f_1$ converge in $L^2$ to the Sobolev
trace, so this trace must equal the stereographic images of those
finite values a.e. This contradicts the constant trace at infinity.
Thus $g_2$ is nonconstant and has a zero at the limiting third
anchor. Local inverse convergence shows that $g_{2,n}(\D)$ contains
a common disk about zero. Accordingly $f_{2,n}(\D)$ contains a
common neighborhood of $\infty$, and disjointness bounds
$f_{1,n}$ on the whole disk.

The two common target neighborhoods give constants $r_0>0$
and $R_0<\infty$ such that the seams lie in
$\{r_0\le |w|\le R_0\}$ for all large $n$ on the extracted
subsequence. Both bounded representatives are now available.
Lemma~\ref{weld:lem:trace} passes their product identity, and
Lemma~\ref{weld:lem:coverage} proves classical coverage.
Every compact subset on either side eventually stays on that
side by local inverse convergence. Joining two nearby points on
opposite sides shows that the entire limiting seam is attained
in Hausdorff distance. The interior cutoff argument of
Theorem~\ref{weld:thm:stability} gives area convergence, since
the input limit has zero boundary area.
Any two limits differ by a Möbius map fixing the three targets,
so are identical.
\end{proof}

\begin{corollary}[Open-neighborhood transfer]\label{loop:cor:open}
Fix a finite-rate classical configuration with interior distinct
anchors in the pattern $(1,1,2)$ and a fixed boundary norm bound.
If its loop lies strictly inside the annulus and its area measure
satisfies the cap inequalities strictly, then sufficiently close
actual input data satisfying that norm bound have outputs in any
prescribed neighborhood of that loop, satisfy $C_\varepsilon$,
and lie in $\mathcal K_{r,R}$.
\end{corollary}
\begin{proof}
Otherwise a violating sequence tending to the fixed input would
contradict Lemma~\ref{loop:lem:anchored}. Cap masses converge because
the limiting classical area measure gives zero mass to the two
smooth cap boundaries. Strict annulus containment is stable under
Hausdorff convergence, and separation follows from the locations
of the first and third area anchors.
\end{proof}

\section{The balanced partition function and compactness}
\label{loop:sec:partition}

\begin{lemma}[An explicit dominating normalizer]
\label{loop:lem:balanced}
For $\delta\in(0,1/2)$ and $m=4/\gamma^2>1$, put
\[
 Z_\gamma^{\rm bal}(\delta)
 =\E[S^{m+1}\one_{\{\delta\le A_1/S\le1-\delta\}}].
\]
Then
\begin{equation}\label{loop:eq:balanced-exact}
 Z_\gamma^{\rm bal}(\delta)=
 \frac{b_\gamma^{m+1}\Gamma(m-1)}{\Gamma(m)^2}
 \int_\delta^{1-\delta}\frac{dt}{t^2(1-t)^2},
 \qquad b_\gamma=\{4\sin(\pi\gamma^2/4)\}^{-1},
\end{equation}
and $\lim_{\gamma\to0}\gamma^2\log Z_\gamma^{\rm bal}(\delta)=-C_*$.
For every fixed $1<b<2$,
\[
 \limsup_{\gamma\to0}\gamma^2\log
 \E[S^{b(m+1)}\one_{\{\delta\le A_1/S\le1-\delta\}}]<\infty.
\]
\end{lemma}
\begin{proof}
The independent inverse-gamma densities, under
$(A_1,A_2)=(st,s(1-t))$, are
\[
 \frac{b_\gamma^{2m}}{\Gamma(m)^2}
 s^{-2m-1}[t(1-t)]^{-m-1}
 \exp\{-b_\gamma/[st(1-t)]\}\dd s\dd t .
\]
Multiplying by $s^{m+1}$ leaves the integral
\[
 \int_0^\infty s^{-m}e^{-b_\gamma/[st(1-t)]}\dd s
 =\Gamma(m-1)\{b_\gamma/[t(1-t)]\}^{1-m}.
\]
This gives \eqref{loop:eq:balanced-exact}. Stirling and
$b_\gamma/m\to1/(4\pi)$ give the claimed logarithmic limit.
For the higher moment put $q=b(m+1)/2$. On the balance window
$A_i\ge\delta S$ for both $i$. Hence independence gives
\[
 \E\!\left[S^{b(m+1)}\one_{\{\delta\le A_1/S\le1-\delta\}}\right]
 \le\delta^{-b(m+1)}
 \left(b_\gamma^q\frac{\Gamma(m-q)}{\Gamma(m)}\right)^2.
\]
Since $q/m\to b/2<1$, both gamma arguments tend to infinity.
Writing $x=q/m$, Stirling gives
\[
 \frac1m\log\left(b_\gamma^q\frac{\Gamma(m-q)}{\Gamma(m)}\right)
 =x\log(b_\gamma/m)+(1-x)\log(1-x)+x+o(1),
\]
which proves the bound. In the distinct two-marked identity
\cite[Lemma 3.1]{AHS}, the perimeter density has an extra
$\ell^2$ and the power of $S$ is $m$ instead. The same estimate
holds there with $q=bm/2$.
\end{proof}

\begin{remark}[Conditional areas under the balanced weight]
Under the normalized balanced tilt of
Lemma~\ref{loop:lem:balanced}, the area fraction $t=A_1/S$ has density
proportional to $[t(1-t)]^{-2}$ on the balance window, independently
of $\gamma$. Given $t$, $S$ has inverse-gamma shape $m-1$ and scale
$b_\gamma/[t(1-t)]$. These conditional laws apply before imposing
the cap and loop restrictions.

There is also a direct classical check. Cut the round sphere at the
unit circle. Its seam length is $\sqrt\pi$, so the two unit-boundary
disk areas are $1/(2\pi)$ and $S=1/\pi$. Their common field is
$\psi(z)=-2\log\pi-2\log(1+|z|^2)$ and
$I_\D(\psi)=4\log2-2$. Hence
\[
 2I_\D(\psi)-4\log(1/\pi)=4\log(4\pi)-4=C_*.
\]

\end{remark}

On finite-rate input data define
\begin{equation}\label{loop:eq:J}
 J=\mathcal I_0-4\log S
   =I_\D(\psi_1)+I_\D(\psi_2)-4\log S .
\end{equation}

\begin{lemma}[Coercivity and deterministic boundary bounds]
\label{loop:lem:coercivity}
On the closed area-balance window $A_1/S\in[\delta,1-\delta]$,
\[
 J\ge (1-b^{-1})\mathcal I_0-C_{b,\delta}/b,
 \qquad 1<b<2 .
\]
Its sublevels there are compact in the enhanced input topology
(including phase and marks). Their boundary $H^{-\sigma}$ norms
are uniformly bounded.
\end{lemma}
\begin{proof}
Use the higher moment in Lemma~\ref{loop:lem:balanced} in the
wider window $[\delta/2,1-\delta/2]$. A local joint LDP lower bound
at a point of the narrower window gives
$4b\log S-\mathcal I_0\le C_{b,\delta}$, which is the inequality.
Goodness of $\mathcal I_0$ and continuity and positivity of $S$
on its sublevels give compactness and lower semicontinuity of $J$.

For the norm bound there is a short argument which avoids any
stronger field topology. The extended norm
$\nu\mapsto\|\nu\|_{H^{-\sigma}}$ is lower semicontinuous for weak
convergence of positive finite measures, since it is the
supremum of pairings against smooth tests of $H^\sigma$ norm at
most one. If a profile of disk rate at most $L$ had norm greater
than $M$, the LDP lower bound for this open norm event would be
at least $-L$. For $M$ large, this contradicts
Proposition~\ref{weld:prop:normtight}, whose upper logarithmic
rate is less than $-L-1$. Thus norm bounds hold uniformly on disk
rate sublevels, and hence on the constrained $J$-sublevels.
\end{proof}

\section{The action identity, with its constant}\label{loop:sec:action}

For $\int_{\CS}e^U dA_0=1$ define
\[
 \mathcal S_0(U)=\frac1{4\pi}\int_{\CS}|\nabla_{g_0}U|^2dA_0
                         +4\int_{\CS}U\,dA_0,\qquad U\in H^1.
\]
Onofri's inequality in this normalization is
\[
 \log\int e^U dA_0\le\int U\,dA_0+
                       \frac1{16\pi}\int|\nabla_{g_0}U|^2dA_0.
\]
Therefore $\mathcal S_0(U)\ge0$, and $\mathcal S_0(0)=0$
\cite{Onofri}.

\begin{proposition}[Disk--sphere--loop action balance]
\label{loop:prop:action}
For any finite-rate classical welded configuration in the above
normalization, let $U$ be its classical area-one ambient field from
Proposition~\ref{weld:prop:ambient}. Then
\begin{equation}\label{loop:eq:action}
 J=C_*+I^{\rm L}(\eta)+\mathcal S_0(U).
\end{equation}
Conversely, every finite-energy $\eta\in\mathcal K_{r,R}$ can be
cut from $(\CS,g_0)$ with $U=0$. Rescaling its two disks to seam
length one and embedding each in the thirds gauge gives finite-rate
input data with $J=C_*+I^{\rm L}(\eta)$, cap inequalities strict,
and the three target marks having distinct interior preimages.
\end{proposition}
\begin{proof}
Write $B_\D$ for the unshifted action of Part~\ref{part:disk}, and
put $\chi_i=\log J_{g_0}f_i$. The classical coordinate identity is
$\psi_i-\log S=U\circ f_i+\chi_i$. Adding a constant $c$ to
$B_\D$ adds $2c$, so
\begin{equation}\label{loop:eq:Bbalance}
 J=\sum_{i=1}^2 B_\D(U\circ f_i+\chi_i)+8\log(2\pi).
\end{equation}
We will prove, for the given finite-energy seam,
\begin{equation}\label{loop:eq:cross}
 \sum_i B_\D(U\circ f_i+\chi_i)
 = I^{\rm L}(\eta)-4-4\log\pi+\mathcal S_0(U).
\end{equation}
For a related expression for the Loewner energy in terms of the two
disk maps on the round sphere, see Michelat and Wang
\cite[Theorem B]{MW}.
For a smooth seam and smooth $U$, the cross term can be computed
by Green's formula. In the disks $\Delta\chi_i=-8\pi e^{\chi_i}$.
The volume term is $4\int U\,dA_0$, while the boundary terms,
including the linear terms of $B_\D$, are the two integrals of
$U$ against signed geodesic curvature. They cancel because the
outward normals are opposite. We give a calculation for a fixed
finite-energy seam which also determines the additive constant
and avoids differentiating its boundary.

\emph{Exterior coordinates.}
First take $U$ smooth on the sphere. In this calculation use the
displayed expression for $\mathcal S_0$ whether or not $U$ is
normalized. By disk automorphism invariance we can use
$f:\D\to\Omega$ and $g:\D^*\to\Omega^*$ with $g(\infty)=\infty$,
$g(z)=az+O(1)$ at infinity. Thus the second disk map is $g(1/z)$.
Set
\[
 u=(\rho+U)\circ g+2\log|g'|,\qquad
 c=U(\infty)-\log\pi-2\log|a|.
\]
At infinity $u(z)=-4\log|z|+c+O(|z|^{-1})$, with gradient of
the remainder $O(|z|^{-2})$. Put
\[
 B_*^{\rm ren}(u)=\lim_{L\to\infty}\left\{
 \frac1{4\pi}\int_{1<|z|<L}|\nabla u|^2\dd^2z-8\log L\right\}
             -\frac1\pi\int_\T \Tr u\,|dz|.
\]
The limit exists by the expansion. If $\bar u(L)$ denotes the
angular average on $|z|=L$, then
\[
 \begin{aligned}
 \frac1{4\pi}\int_{1<|z|<L}
   \left(|\nabla(u+4\log|z|)|^2-|\nabla u|^2\right)\dd^2z
 =4(\bar u(L)-\bar u(1))+8\log L .
 \end{aligned}
\]
After inversion the disk field is $u(1/z)-4\log|z|$.
The disk boundary term adds $2\bar u(1)$. Since
$\bar u(L)+4\log L\to c$, this proves
\begin{equation}\label{loop:eq:inversion}
 B_\D\bigl(u(1/z)-4\log|z|\bigr)=B_*^{\rm ren}(u)+4c .
\end{equation}

\emph{Truncation at infinity.}
Let $\rho_T=\rho$ on $|w|\le T$ and $\rho_T=\rho(T)$ outside,
where $T$ is large enough to contain the seam and the bounded
component. The function $(\rho_T+U)/2$ has finite planar Dirichlet
integral. In the normalization of \cite[Theorem 3.6]{VW}, the
exterior action on a finite-energy function is
\[
 B_{\D^*}(v)=\frac1{4\pi}\int_{\D^*}|\nabla v|^2\dd^2z
                    -\frac1\pi\int_\T\Tr v\,|dz|.
\]
The minus sign comes from the exterior curvature of the circle.
Applying that theorem gives
\begin{align}
 B_\D\bigl((\rho+U)\circ f+2\log|f'|\bigr)
 &+B_{\D^*}\bigl((\rho_T+U)\circ g+2\log|g'|\bigr)
 \nonumber\\
 &=I^{\rm L}(\eta)+
       \frac1{4\pi}\int_\C|\nabla(\rho_T+U)|^2\dd^2w .
 \label{loop:eq:planar}
\end{align}
In the exterior source the truncation boundary $|g(z)|=T$
lies within a bounded distance of the circle of radius $T/|a|$.
In the annulus between the two cutoffs the untruncated squared
gradient is $O(T^{-2})$ and the area is $O(T)$.
Beyond the truncation the remaining gradient is $O(|z|^{-2})$.
The trace at $|z|=1$ is unchanged. The second term on the left
of \eqref{loop:eq:planar} is therefore
\[
 B_*^{\rm ren}(u)+8\log(T/|a|)+o(1).
\]

On the right of \eqref{loop:eq:planar}, radial integration gives
\[
 \frac1{4\pi}\int_\C|\nabla\rho_T|^2\dd^2w
 =4\left(\log(1+T^2)+\frac1{1+T^2}-1\right)
 =8\log T-4+o(1).
\]
Using $\Delta\rho=-8\pi e^\rho$ and
$\partial_r\rho(T)=-4T/(1+T^2)$ yields
\[
 \frac1{2\pi}\int_{|w|<T}\nabla U\cdot\nabla\rho\dd^2w
 =4\int_{|w|<T}U\,dA_0
 -\frac{4T^2}{1+T^2}\bar U(T)
 =4\int_{\CS}U\,dA_0-4U(\infty)+o(1).
\]
Here $\bar U(T)$ is the angular average of $U$ on the target
circle. The remaining Dirichlet term is conformally invariant.
After subtracting $8\log T$ in \eqref{loop:eq:planar} and using
\eqref{loop:eq:inversion}, the terms besides
$I^{\rm L}(\eta)+\mathcal S_0(U)$ sum to
\[
 -4-4U(\infty)+8\log|a|+4c=-4-4\log\pi.
\]
This proves \eqref{loop:eq:cross} for smooth $U$.

\emph{The Sobolev limit.}
Take smooth $U_j\to U$ in $H^1(\CS,g_0)$. Conformal invariance
bounds the Dirichlet integral of $(U_j-U)\circ f_i$ by the
corresponding integral on the sphere. Its $L^2$ norm on a fixed
interior subdisk tends to zero since $J_{g_0}f_i$ is bounded below
there. Poincaré's inequality with the mean taken on that subdisk
then gives convergence in $H^1(\D)$ and hence convergence of the
traces. Thus \eqref{loop:eq:cross} passes to the limit after the
point values at infinity have canceled. Combined with
\eqref{loop:eq:Bbalance} this proves \eqref{loop:eq:action}, since
$8\log(2\pi)-4-4\log\pi=C_*$.

\emph{Realizing the minimum at a prescribed loop.}
For a finite-energy $\eta\in\mathcal K_{r,R}$ let
$\ell=\int_\eta ds_{g_0}$. The seam is chord-arc, so
$0<\ell<\infty$. Cut the round metric along $\eta$ and set
\[
 \psi_i=\log J_{g_0}f_i-2\log\ell,\qquad
 A_i=\frac{dA_0(\Omega_i)}{\ell^2},\qquad S=\ell^{-2}.
\]
These fields lie in $H^1$ by the argument of
Proposition~\ref{weld:prop:ambient}. Each has boundary length one
and induces the same normalized arclength on the seam. Choose
roots and precompose by the automorphisms placing the thirds at
the designated points. Take the phase realizing the given
identification. The marks $0,r/4,\infty$ have distinct interior
preimages in pattern $(1,1,2)$. The normalized area is $dA_0$, so
the two cap inequalities are strict by \eqref{loop:eq:epsilon}.
The ambient field is $U=0$, which gives
$J=C_*+I^{\rm L}(\eta)$ as required.
\end{proof}

\section{Approximating the hard annulus boundary}
\label{loop:sec:boundary}

\begin{lemma}[Interior approximation at no energy cost]
\label{loop:lem:interior}
Every finite-energy $\eta\in\mathcal K_{r,R}$ has approximations
$\eta_j$ contained in $\{r<|w|<R\}$, separating $0$ and $\infty$,
with $\eta_j\to\eta$ in Hausdorff distance and
$I^{\rm L}(\eta_j)\to I^{\rm L}(\eta)$.
\end{lemma}
\begin{proof}
Let $K_-=\eta\cap r\T$ and $K_+=\eta\cap R\T$.
If one is empty, a small radial dilation in the appropriate direction
suffices. If both are nonempty, each is a proper compact subset of
its circle, since a Jordan curve containing an entire circle equals that
circle. The complement of $K_-\cup K_+$ is connected, since a gap
in each of the two circles allows passage through both.
Mergelyan's theorem \cite{Mergelyan} supplies a polynomial $P$ with
$\Re P>1/2$ on $K_-$ and $\Re P<-1/2$ on $K_+$.

Let $F_t$ be the small positive-time holomorphic flow of
$\dot w=wP(w)$. It is defined and univalent on a neighborhood of
the closed disk of radius $R$, fixes $0$, and tends to the identity
in every smooth norm there. At the inner contact set,
$\partial_t\log|F_t(w)|$ is strictly positive, and at the outer
contact set it is strictly negative. Compactness and continuity give these
signs on fixed neighborhoods of the contact sets for small $t$.
The remaining points have positive distance from the two boundary
circles. Hence $F_t(\eta)$ lies strictly in the annulus for all
sufficiently small $t>0$. It remains Jordan and surrounds $0$.

Let $f:\D\to\Omega$ be the interior conformal map. Its
pre-Schwarzian is square integrable, and
\[
 \frac{(F_t\circ f)''}{(F_t\circ f)'}-\frac{f''}{f'}
 =\left(\frac{F_t''}{F_t'}\circ f\right)f'
 \longrightarrow0\quad\hbox{in }L^2(\D),
\]
because $F_t''/F_t'\to0$ uniformly and
$\int_\D|f'|^2=\operatorname{Area}(\Omega)<\infty$.
The finite-energy characterization and continuity of the universal
Liouville action under this convergence give energy convergence
\cite[Theorem 2.6 and Lemma 2.7]{VW}. For convergence of the
pre-Schwarzian derivatives under Weil--Petersson convergence,
see \cite[Corollaries A.4 and A.6]{TT}.
Choose a sequence $t\downarrow0$.
\end{proof}

\section{Localized weighted bounds and the normalizer}
\label{loop:sec:bounds}

\begin{proposition}[Unnormalized loop bounds]\label{loop:prop:bounds}
For a closed $F\subset\mathcal H$ and an open $G\subset\mathcal H$,
\begin{align}
 \limsup_{\gamma\downarrow0}\gamma^2\log Z_\gamma(F)
 &\le -C_*-\inf_{F\cap\mathcal K_{r,R}}I^{\rm L},\label{loop:eq:upper}\\
 \liminf_{\gamma\downarrow0}\gamma^2\log Z_\gamma(G)
 &\ge -C_*-\inf_{G\cap\mathcal K_{r,R}}I^{\rm L}.\label{loop:eq:lower}
\end{align}
In particular $0<Z_\gamma<\infty$ for small $\gamma$ and
\eqref{loop:eq:normalizer} holds.
\end{proposition}
\begin{proof}
The cap and annulus events imply
$A_1/S\in[\varepsilon,1-\varepsilon]$. Thus
$Z_\gamma\le Z_\gamma^{\rm bal}(\varepsilon)<\infty$ and the
normalizer upper rate is at most $-C_*$.

\emph{Upper bound.}
Write $D_\gamma$ for the enhanced inputs, including the marks and
phase, and $N$ for the sum of the two boundary $H^{-\sigma}$ norms.
Let $B_{\rm a}=\{\varepsilon\le A_1/S\le1-\varepsilon\}$.
Fix $1<b<2$. Lemma~\ref{loop:lem:balanced} gives a finite upper
logarithmic bound $C_b$ for $\E[S^{b(m+1)}\one_{B_{\rm a}}]$.
For any input event $E$, Hölder therefore gives
\begin{align}
 \limsup_{\gamma\downarrow0}\gamma^2
  \log\E[S^{m+1}\one_{B_{\rm a}}\one_E]
 \le \frac{C_b}{b}+
 (1-1/b)\limsup_{\gamma\downarrow0}\gamma^2\log\PP(E).
 \label{loop:eq:exception}
\end{align}
The right side tends to $-\infty$ for $E=\{N>M\}$ as $M\to\infty$
by Proposition~\ref{weld:prop:normtight}. Small and large $S$ can
be removed directly. For $0<t<1<L$ the two contributions are
bounded respectively by
\[
 t^{m+1},\qquad
 L^{-(b-1)(m+1)}\,\E[S^{b(m+1)}\one_{B_{\rm a}}].
\]
Their upper logarithmic rates are at most $4\log t$ and
$C_b-4(b-1)\log L$. These estimates hold before division by
$Z_\gamma$.

Fix $t,L,M$. In the input space let $D$ be the closure of all
data with $t\le S\le L$ and $N\le M$ admitting an actual Jordan
welding in the three-point normalization, satisfying the two cap
conditions and with loop in $F\cap\mathcal K_{r,R}$. We allow both
label patterns and take the closure over all small parameters at
once. This is a single closed set independent of $\gamma$. The
event being estimated projects into $D$, whether or not welding
is a continuous map on the full input space.

If $y\in D$ has finite input rate, take a sequence of witnessing
data and choose one welding for each. Pass to a subsequence of
fixed label pattern, interchanging the disks if necessary.
Theorem~\ref{weld:thm:stability} applies since the input limit is
on the classical graph and the bounds on $N$ are uniform.
It puts the limiting loop in $\mathcal K_{r,R}$ and hence in
$F\cap\mathcal K_{r,R}$ by closedness of $F$. The closed caps
retain their lower mass bounds by Portmanteau. The marks are the
inverse images of the three targets and are interior and distinct
by local inverse convergence. Consequently
Proposition~\ref{loop:prop:action} and Onofri's inequality give
\[
 \mathcal I_0(y)-4\log S(y)
 \ge C_*+\inf_{F\cap\mathcal K_{r,R}} I^{\rm L}.
\]

On $[t,L]$, $\gamma^2\log S^{m+1}=(4+\gamma^2)\log S$
converges uniformly to $4\log S$. Cover $[t,L]$ by finitely
many closed intervals $H$ on each of which $4\log S$ oscillates
by at most $\xi>0$. The input upper bound on
$D\cap\{S\in H\}$ bounds the logarithmic contribution of this
interval by
\[
 \sup_{s\in H}4\log s-\inf_{D\cap\{S\in H\}}\mathcal I_0
 \le \xi-\inf_{D\cap\{S\in H\}} J .
\]
Use $J=+\infty$ off the finite-rate graph here. The finite union
costs the maximum of these rates. Let $\xi\downarrow0$ and remove
$t,L,M$ using the preceding tail bounds to obtain
\eqref{loop:eq:upper}.

\emph{Lower bound.}
First take a finite-energy
$\eta\in G\cap\mathcal K_{r,R}$ strictly inside the annulus.
Use the round-sphere cut data of Proposition~\ref{loop:prop:action},
including interior anchors. Their input cost minus logarithmic
weight is $J=C_*+I^{\rm L}(\eta)$.
Let $y$ be this input, with total area $S(y)$. Both disk area
fractions are strictly between $\varepsilon$ and $1-\varepsilon$,
since the round sphere satisfies the cap inequalities strictly.
By \eqref{loop:eq:exception} choose $M>N(y)$ so large that the
upper logarithmic rate of the balanced contribution of $N>M$
is below $-J(y)-2$. For $0<\xi<1$,
Corollary~\ref{loop:cor:open} gives an open neighborhood $O$ of
$y$ such that all actual inputs in $O$ with $N\le M$ have the
required outputs. Shrink $O$ inside $B_{\rm a}$ and impose
$|4\log S-4\log S(y)|<\xi$ there. Then
\[
 Z_\gamma(G)\ge
 \E[S^{m+1}\one_{\{D_\gamma\in O\}}]
 -\E[S^{m+1}\one_{B_{\rm a}}\one_{\{N>M\}}].
\]
The first expectation has lower logarithmic rate at least
$4\log S(y)-\xi-\mathcal I_0(y)=-J(y)-\xi$ by
Lemma~\ref{loop:lem:marks}. The second term is exponentially
smaller, so its subtraction leaves this lower bound unchanged.
Let $\xi\downarrow0$ and optimize over such $\eta$.
Lemma~\ref{loop:lem:interior} includes finite-energy loops touching
the hard annulus boundary, and proves \eqref{loop:eq:lower}.

Take a round circle of radius strictly between $r$ and $R$.
Its energy is zero and its round-sphere cut satisfies the cap
inequalities strictly. The same lower bound with $G=\mathcal H$
gives lower normalizer rate at least $-C_*$ and positivity for
all sufficiently small $\gamma$. This completes the normalizer
calculation and the proof.
\end{proof}

\section{Goodness and identification of the probability law}
\label{loop:sec:completion}

\begin{lemma}[Compact loop energy sublevels under the restriction]
\label{loop:lem:good}
The function \eqref{loop:eq:rate} is lower semicontinuous on
$\mathcal H$ and has compact sublevels.
\end{lemma}
\begin{proof}
Consider a sequence in $\mathcal K_{r,R}$ of bounded energy.
Pass first to a subsequence on which the energies approach their
original liminf. We keep the notation $\eta_n$ for this sequence.
Cut each from the same round sphere $U=0$, rescale to seam length
one, and choose its source thirds gauges and the three fixed
target inverse coordinates. The resulting input costs satisfy
$J_n=C_*+I^{\rm L}(\eta_n)$ and the area balance holds with the
fixed $\varepsilon$ because both cap masses are unchanged.
Lemma~\ref{loop:lem:coercivity} bounds their disk rates and gives
compactness of inputs and uniform boundary Sobolev bounds.
The phase and inverse-coordinate triples have convergent
subsequences. Theorem~\ref{weld:thm:stability} gives a finite-energy
Jordan limit $\eta\in\mathcal K_{r,R}$.

All normalized area measures are exactly $dA_0$, so their limit
is $dA_0$. The classical field constructed from the limiting disk
data is therefore $U=0$. The action identity and lower
semicontinuity of $J$ give
\[
 C_*+I^{\rm L}(\eta)=J_{\rm limit}
                  \le\liminf_n J_n
                  =C_*+\liminf_n I^{\rm L}(\eta_n).
\]
Here lower semicontinuity of $J$ follows from that of the input
rate and continuity of $S$ on its bounded rate sublevel.
Thus no bounded-energy sequence can have a non-Jordan or
unrestricted Hausdorff limit. The hyperspace of nonempty compact
subsets of the closed annulus is compact, and the argument proves
both lower semicontinuity and compactness of every finite sublevel.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{loop:thm:main}]
Proposition~\ref{loop:prop:bounds} proves that $Z_\gamma$ is
positive and finite with logarithmic rate $-C_*$.
Lemma~\ref{loop:lem:factor} identifies its normalized loop marginal
exactly with $P_{\gamma^2}^{r,R}$ and proves finiteness and
positivity of the restricted MKS mass.
For each test set subtract $\gamma^2\log Z_\gamma$ from the
logarithmic bounds \eqref{loop:eq:upper} and \eqref{loop:eq:lower}.
By \eqref{loop:eq:normalizer} the additive constant cancels.
Since $\kappa=\gamma^2$, these are the required upper and lower
bounds at speed $\kappa^{-1}$. Lemma~\ref{loop:lem:good} proves
goodness. The round-sphere construction in
Proposition~\ref{loop:prop:action} attains the lower bound on
the cost of every prescribed finite-energy loop. More explicitly,
for such a loop the infimum over its admissible classical preimages
is
\[
 \inf J=C_*+I^{\rm L}(\eta),
\]
since the additional sphere action is nonnegative and the round
field has zero sphere action. This choice satisfies the area cutoff
strictly, and the auxiliary phase and marks contribute zero
additional rate by Lemma~\ref{loop:lem:marks}.
\end{proof}

\begin{remark}[Which normalizer has been computed]
The explicit free energy \eqref{loop:eq:normalizer} is for the
partition function in the two \emph{probability} disk laws
\eqref{loop:eq:Zmeasure}. For a given central charge, the restriction
property determines the simple MKS loop measure up to a positive
multiplicative constant \cite[Theorem 1.3]{BJ}. This constant may depend on $\kappa$. Accordingly we do not assign an absolute logarithmic
rate to $\mathfrak m_\kappa(\mathcal K_{r,R})$ alone without
specifying and evaluating both the AHS constant and the sphere
factor in \eqref{loop:eq:factor}. Only the product
$d_\gamma\Sigma_\gamma(C_\varepsilon)\,
\mathfrak m_{\gamma^2}(\mathcal K_{r,R})$ is $Z_\gamma$.
\end{remark}

\section{How the LDP depends on the restriction}
\label{loop:sec:restriction-dependence}

The argument of Lemma~\ref{loop:lem:factor} permits any nonnegative
measurable function $F$ of the normalized, three-marked sphere alone
with positive finite integral in the sphere factor. Indeed one may
retain the whole normalized field in that lemma, and the same
multiplicative factor then cancels in the ratio defining the loop
law. The choice of a cutoff containing the round field
strictly was used to compute the source normalizer and provide
simple lower-bound profiles. A cutoff involving the loop, its
quantum seam length, or the two component areas relative to that
loop is not covered by this independence argument.

For geometric restrictions the precise statement is conditional
normalization of the energy. The regularity condition below is
sufficient for the lower bound. Finiteness of the restricted mass
alone gives no such lower bound.

\begin{proposition}[Further fixed geometric restrictions]
\label{loop:prop:further-restriction}
Work in $\mathcal X=\mathcal K_{r,R}$ with its relative spherical
Hausdorff topology. Let $C\subset\mathcal X$ be closed in that
topology and put
\[
 e_C=\inf_{\eta\in C}I^{\rm L}(\eta)<\infty.
\]
Suppose every finite-energy $\eta\in C$ can be approximated by
$\eta_n\in\operatorname{int}_{\mathcal X}C$ with
$\eta_n\to\eta$ and $I^{\rm L}(\eta_n)\to I^{\rm L}(\eta)$.
Then the normalized restriction of $\mathfrak m_\kappa$ to $C$
has a good LDP, at speed $\kappa^{-1}$, with rate on $\mathcal H$
\[
 I_C(\eta)=
 \begin{cases}
 I^{\rm L}(\eta)-e_C,&\eta\in C,\\
 +\infty,&\eta\notin C.
 \end{cases}
\]
The restriction has positive finite mass for all sufficiently small
$\kappa$, and its mass relative to the original annulus restriction
satisfies
\[
 \lim_{\kappa\downarrow0}\kappa\log
 \frac{\mathfrak m_\kappa(C)}
      {\mathfrak m_\kappa(\mathcal K_{r,R})}=-e_C.
\]
\end{proposition}
\begin{proof}
Theorem~\ref{loop:thm:main} also gives a good LDP on
$\mathcal X$. Relative open sets are intersections with ambient
open sets, and a relative closed set has ambient closure whose
extra points lie outside $\mathcal X$, where $I_{r,R}=+\infty$.
The assumed approximation gives, for each relative open $G$,
\[
 \inf_{G\cap\operatorname{int}_{\mathcal X}C}I^{\rm L}
 =\inf_{G\cap C}I^{\rm L}.
\]
The closed-set upper bound and open-set lower bound therefore
show
$\kappa\log P_\kappa^{r,R}(C)\to-e_C$.
For the lower bound on $G\cap C$ use
$G\cap\operatorname{int}_{\mathcal X}C$. For the upper bound
on $F\cap C$ use closedness of $F\cap C$. Division by
$P_\kappa^{r,R}(C)$ gives the asserted LDP on $\mathcal X$.
Its sublevels are the intersections of $C$ with compact
$I_{r,R}$-sublevels and hence are compact also in $\mathcal H$.
The continuous inclusion into $\mathcal H$ gives the stated
ambient good rate. The finite value of $e_C$ and the lower bound
give eventual positivity. Finiteness follows by domination by
the annulus restriction.
\end{proof}

In particular, every annulus restriction of
Theorem~\ref{loop:thm:main} contains concentric circles, so its
minimum energy is zero. Changing $r,R$ changes the allowed loops
but adds no energy term on the common allowed loops. For a
smaller closed annulus inside the original one, the regularity
condition in Proposition~\ref{loop:prop:further-restriction} follows from
the energy-preserving strict-annulus approximation of
Lemma~\ref{loop:lem:interior}. This also checks consistency under
nested annulus restrictions. A different regular geometric
restriction with $e_C>0$ instead subtracts that positive minimum.
A zero-measure or $\kappa$-dependent geometric restriction needs
its own analysis. There is no unrestricted probability LDP for
the original infinite measure asserted here.

\Needspace{36\baselineskip}
\addtocontents{toc}{\protect\setcounter{tocdepth}{-2}}
\appendix
\section{The sharp disk trace inequality}\label{app:trace}

We give the coefficient argument for \eqref{disk:eq:trace}
(see \cite[pp.~157--159]{OPS}) to fix the equality cases used
in Proposition~\ref{disk:prop:identify}.
Let $w\in H^1(\D)$ be real and write $w_0$ for the mean of its
boundary trace. The harmonic extension of the trace is
$w_0+2\Re h$, where $h(z)=\sum_{k\ge1}a_kz^k$. Orthogonality to
zero-trace functions gives
\[
 \sum_{k\ge1}k|a_k|^2
 =\frac1{4\pi}\int_\D|\nabla(2\Re h)|^2\dd^2z
 \le\frac1{4\pi}\int_\D|\nabla w|^2\dd^2z,
\]
with equality precisely for harmonic $w$.

Write $\exp h(z)=\sum_{n\ge0}b_nz^n$. For a partition
$\sum_{k\ge1}kj_k=n$ use the weights
$p_j=\prod_{k\ge1}(k^{j_k}j_k!)^{-1}$. For each fixed $n$ these
weights sum to one, as follows by taking the coefficient of $z^n$
in $\exp(\sum_{k\ge1}z^k/k)=(1-z)^{-1}$. Thus
\[
 b_n=\sum_{\sum kj_k=n}p_j\prod_k(ka_k)^{j_k},
 \qquad
 |b_n|^2\le\sum_{\sum kj_k=n}p_j\prod_k|ka_k|^{2j_k}.
\]
Summing the nonnegative terms over $n$ gives
\[
 \sum_{n\ge0}|b_n|^2\le
 \prod_{k\ge1}\sum_{j\ge0}\frac{(k|a_k|^2)^j}{j!}
 =\exp\left(\sum_{k\ge1}k|a_k|^2\right).
\]
In particular $\exp h$ belongs to the Hardy space $H^2$.
Its radial boundary values agree a.e. with the exponential of
the radial values of $h$. Parseval therefore identifies the left
side with $(2\pi)^{-1}\int_\T e^{\Tr w-w_0}|dz|$. Taking logarithms
proves \eqref{disk:eq:trace}.

Equality requires equality for every $n$ in the weighted
Cauchy--Schwarz inequality. Comparing the partition consisting of
$n$ ones with the single part $n$ gives $na_n=a_1^n$. Conversely,
these relations make all products for a fixed $n$ equal. Finite
Dirichlet energy forces $|\xi|<1$ for $\xi=a_1$. Thus the complete
list of equality fields is
\[
 w(z)=w_0-2\log|1-\xi z|,\qquad |\xi|<1.
\]
If $w=\psi/2$ and $\int_\T e^w|dz|=1$, the Poisson kernel integral
gives $e^{w_0}=(1-|\xi|^2)/(2\pi)$. Equivalently
$\psi=-2\log(2\pi)+2\log|a'|$ with
$a(z)=(z-\bar\xi)/(1-\xi z)$. This proves the claimed equality
classification, including constant fields.

\clearpage
\phantomsection

\addtocontents{toc}{\protect\setcounter{tocdepth}{2}}
\end{document}